\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Kloosterman sums at ratios over long intervals},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathcal H}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\op}{\mathrm{op}}
\newcommand{\st}{\mathop{\sum}\nolimits^{*}}

\newcommand{\GG}{\mathbb G_m}
\newcommand{\AAa}{\mathcal A}

\newcommand{\JJ}{\mathcal J}
\newcommand{\FF}{\mathcal F}
\newcommand{\LL}{\mathcal L}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Aaff}{\mathbb A}

\newcommand{\avg}{\mathop{\mathbb E}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\bfx}{\mathbf x}
\newcommand{\bfw}{\mathbf w}
\newcommand{\bfv}{\mathbf v}
\newcommand{\bfu}{\mathbf u}
\newcommand{\Zp}{\mathbf Z_p}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\vp}{v_p}

\newcommand{\vhigh}{q_{\ge3}}
\newcommand{\ppdiv}{\mathrel{\|}}
\begin{document}
\begin{center}
{\LARGE\bfseries Kloosterman sums at ratios over long intervals\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $K_q$ denote the classical Kloosterman sum divided by $\sqrt q$.
For every modulus $q$ and every unit $a$, we obtain a power
saving over $\sqrt q$ for the operator norm of the matrix
$K_q(ax/y)$ restricted to two intervals of lengths at most
$q^{5/8-\varepsilon}$. The denominator runs over units.
Both intervals can start anywhere. Lengths up to
$q^{2/3-\varepsilon}$ are admissible, for instance, if the
product of the prime powers exactly dividing $q$ with exponent
at least three is at least $q^{1/7}$.

Consider products of two smoothly weighted variables and a
third variable of length $Y$. Write $X$ for the product of
the lengths. If the first two lengths have product at least
$X^{11/16+\varepsilon}$, the discrepancy in each reduced
residue class is $O(X^{1-c}/q)$ for every $q\le X^{1/2+\delta}$,
for some $c,\delta>0$ depending on $\varepsilon$. The third
variable can carry any coefficients of Euclidean norm at
most $\sqrt Y$. We also obtain a mean square bound for
sharp cutoffs, with intervals and a monotone boundary
chosen separately for each value of the third variable.

The fourth moment of the singular values leads to a sum on
four frequencies. Homogeneity reduces the cost of a translation
moment to three parameters. We use geometric monodromy
$\mathrm{SO}_{15}$ at primes, an incidence estimate for the
critical points at prime squares, and polynomial phases at
higher powers.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.22em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{How long can the two intervals be?}\label{sec:ratios}

Write $e(t)=\exp(2\pi i t)$, $e_q(t)=e(t/q)$ and
\[
 K_q(c)=\frac{1}{\sqrt q}\st_{w\bmod q}e_q(w+c/w),
 \qquad q\ge2.
\]
A star restricts a residue variable to the units. Divisions inside
$e_q$ and $K_q$ are in $\Z/q\Z$. For a unit $a$ consider
\begin{equation}\label{eq:bilinear}
  \mathcal S_a(\alpha,\beta)
     =\sum_{x\in I}\ \sum_{\substack{y\in J\\(y,q)=1}}
                      \alpha_x\beta_y K_q(ax/y).
\end{equation}
Here $I,J$ are intervals of residues, with wraparound allowed,
and the coefficients are arbitrary complex numbers.
There is no unit condition on $x$. We take the Euclidean norms
of $\alpha$ on $I$ and $\beta$ on the units in $J$.

On length scales above $\sqrt q$ an estimate from opening the
Kloosterman sum is hard to improve. Indeed,
\begin{equation}\label{eq:unitary}
 \AAa(x,y)=\frac{1}{\sqrt q}K_q(ax/y)
       =\frac1q\st_{w\bmod q}e_q\left(xw+\frac{a}{wy}\right)
\end{equation}
is a contraction. It is a product of two unitary Fourier matrices
with restriction to units and permutations of the units.
Thus $|\mathcal S_a|\le\sqrt q\|\alpha\|_2\|\beta\|_2$,
even on the complete residue sets. For example, on two intervals
of length $q^{0.55}$ this already saves $q^{0.05}$ over using
the Weil bound entry by entry, up to $q^{o(1)}$.
Can one save a further power by using both intervals?

\begin{thm}\label{th:main}
Fix $\eps>0$. There is $c=c(\eps)>0$ such that for every
$q\ge2$, every unit $a$ and all $I,J$ of cardinalities
at most $q^{5/8-\eps}$,
\begin{equation}\label{eq:saving}
      |\mathcal S_a(\alpha,\beta)|
            \ll_\eps q^{1/2-c}\|\alpha\|_2\|\beta\|_2 .
\end{equation}
One may take lengths up to $q^{2/3-\eps}$ in each of the
following cases.
\begin{enumerate}
\item $\displaystyle \vhigh=\prod_{p^\nu\ppdiv q,\ \nu\ge3}p^\nu
\ge q^{1/7}$, in particular $q=p^\nu$ with $\nu\ge3$.
\item $q$ is cube-free and has a divisor $d$ with
$|\log_q d-1/3|\le\eps/2$.
\item $q$ is cube-free and $d^2\mid q$ for some
$q^{1/12}\le d\le q^{1/3}$.
\end{enumerate}
The same bounds hold for arithmetic progressions with any
invertible steps.
\end{thm}

For a progression divide each variable by its step and adjust
$a$. In the example of length $q^{0.55}$, for squarefree $q$
one can take a saving of $q^{1/1088-o(1)}$, or
$q^{1/1024-o(1)}$ if $J$ is centred at zero, by
Theorem~\ref{th:region}. Theorem~\ref{th:unequal} below
allows unequal lengths at every cube-free modulus. For
example $q^{0.54}$ in $x$ and $q^{0.70}$ in $y$ are admissible.

Here is a version which keeps track of two sizes of a divisor.
A convenient way to split the modulus is to retain a cube-free
factor for a moment estimate and to simplify the phases of
the remaining factors by taking a suitable step. The size of
the radical controls the length required for this step.

\begin{thm}\label{th:factor}
Write $q=Qm_0$, $(Q,m_0)=1$, with $m_0$ cube-free. Put
\begin{equation}\label{eq:thresholddef}
 \lambda=\log_q Q,\qquad \rho=\log_q\rad Q,\qquad
 \theta_0=\max\left(\frac13,\rho,\frac38(1-\lambda)+\frac\rho4\right).
\end{equation}
If $\theta_0\le 3/8$, \eqref{eq:saving} holds for
$|I|,|J|\le q^{1-\theta_0-\eps}$, uniformly in the factorisation.
\end{thm}

For example, if $q$ is squarefree and $Q$ is near $q^{1/5}$,
the threshold for the intervals is $q^{13/20}$, with a fixed
power to spare. The same threshold corresponds to $Q$ the
square of a squarefree integer near $q^{1/20}$, since $\rho$
is then near $1/20$ and $\lambda$ near $1/10$.

\subsect{Two smooth factors in a residue class}
Consider three lengths $A,B,Y\ge1$ with $X=ABY$. Let $f,g$ be
smooth functions supported on $[1,2]$ and let $\gamma_y$
be arbitrary complex coefficients for $Y\le y<2Y$, denoted
by $y\sim Y$. Assume that
\[
 \|f^{(i)}\|_\infty+\|g^{(i)}\|_\infty\le X^{o(1)}\quad(i\ge0
 \text{ fixed}),\qquad \|\gamma\|_2\le X^{o(1)}\sqrt Y.
\]
All these bounds are uniform over the family being considered.
The estimates are uniform for these weights, even when they
are chosen after fixing the modulus and the reduced class.
In particular, signs in $\gamma_y$ may be selected separately
for each $y$ and each such choice. Put
\begin{equation}\label{eq:discrepancy}
 D(q,a)=
 \sum_{y\sim Y}\gamma_y\sum_{m,n\in\Z} f(m/A)g(n/B)
       \left(\ind_{ymn\equiv a\bmod q}
                  -\frac{\ind_{(ymn,q)=1}}{\varphi(q)}\right).
\end{equation}
The maximum below is over the reduced classes.

\begin{thm}\label{th:progressions}
For every $\xi>0$ there are $\delta,c>0$ depending only on
$\xi$ such that if $AB\ge X^{11/16+\xi}$ then
\begin{align}
 \max_a^*|D(q,a)|&\ll X^{1-c}/q
              \quad(q\le X^{1/2+\delta}),\label{eq:individual}\\
 \sum_{q\le X^{1/2+\delta}}\max_a^*|D(q,a)|&\ll X^{1-c}.
       \label{eq:average}
\end{align}
More generally we may use the condition
$AB\ge X^{(1+\theta_0)/2+\xi}$ at each $q$ with a factorisation
as in Theorem~\ref{th:factor}, restricting the sum accordingly.
In particular $AB\ge X^{2/3+\xi}$ suffices when $\vhigh\ge q^{1/7}$.
One may replace $y\sim Y$ throughout by any arithmetic
progression of the same cardinality, with step coprime to $q$,
chosen after fixing $q,a$. The starting value of $X$ may
also depend on the uniform bounds on the weights.
\end{thm}

The exponent $\delta$ in this theorem may be very small.
For a fixed level we give numerical ranges, distinguishing
the individual and averaged conclusions. In the following
statement put $q_*=\prod_{p^\nu\ppdiv q,\ \nu\ge2}p^\nu$.

\begin{thm}\label{th:decimal}
Let $\delta=10^{-5}$. In each row of the table assume $AB\ge X^w$
and restrict both estimates to the indicated moduli. For some
absolute $c,\eta>0$, \eqref{eq:average} holds over all these
moduli and \eqref{eq:individual} holds with the extra condition
in the last column.
\[
\begin{array}{c l c}
\toprule
 w&\text{Divisor condition on }q & \text{Individual estimate}\\
\midrule
 0.69141&\text{none}&\vhigh\le X^\eta\\
 0.67852&R\mid q,\quad X^{0.1000403}\le R\le X^{0.1000405}
                                                &q_*\le X^\eta\\
 0.67050&R\mid q,\quad q^{0.3333}\le R\le q^{0.33337}
                                                &q_*\le X^\eta\\
 0.67025&R\mid q,\quad q^{0.32799}\le R\le q^{0.32801}
                                                &q_*\le X^\eta\\
\bottomrule
\end{array}
\]
\end{thm}

\begin{cor}\label{cor:continuous}
Fix $0\le\rho_0\le1/3$ and $\xi>0$. There are
$\kappa,\delta,c,\eta>0$ depending only on these parameters such
that if
\[
 AB\ge X^{(11-\rho_0)/16+\xi},\qquad
                R\mid q,\quad q^{\rho_0-\kappa}\le R\le q^{\rho_0+\kappa}
\]
for some $R$, then \eqref{eq:average} holds over these moduli and
\eqref{eq:individual} holds for these moduli with $q_*\le X^\eta$.
The individual estimate also holds without this last restriction
if the length condition is replaced by
\[
 AB\ge X^{w(\rho_0)+\xi},\qquad
 w(\rho_0)=\max\left(\frac{11-\rho_0}{16},
                         \frac{18+7\rho_0}{30}\right).
\]
In this latter assertion we may also take progressions in $y$
as in Theorem~\ref{th:progressions}.
\end{cor}

For $\rho_0\le21/71$ the two length conditions coincide.
The minimum of $w$ is $95/142$, attained at $21/71$.
Here is a version with a different sharp cutoff for each
value of the third variable.

\begin{cor}\label{cor:sharp}
In all ranges of Theorems~\ref{th:progressions} and~\ref{th:decimal}
and Corollary~\ref{cor:continuous}, with the same choices of
denominators, both estimates hold with possibly smaller $c,\eta$
for $D(q,a)$ replaced by
\begin{equation}\label{eq:sharp}
 E_2(q,a)=\sqrt Y\left(\sum_{y\sim Y} E_y^2\right)^{1/2},
 \quad E_y=\max_{\mathcal D}
   \abs{\sum_{(m,n)\in\mathcal D}
      \left(\ind_{ymn\equiv a\bmod q}
          -\frac{\ind_{(ymn,q)=1}}{\varphi(q)}\right)}.
\end{equation}
The maximum is over the integer points of rectangles in
$[A,2A]\times[B,2B]$ with the optional restriction
$n\le F(m)$ for any monotone function $F$ in either direction.
The class $a$ is common to all $y$ for a given $q$.
In particular $\sum_{y\sim Y}E_y\ll E_2(q,a)$ by Cauchy--Schwarz.
\end{cor}

For instance one can impose $ymn\le Z$ and choose $Z$ after
fixing $y$. With a divisor near the cube root,
Corollary~\ref{cor:continuous} gives the threshold
$AB\ge X^{2/3+\xi}$.

\subsect{An example on the full set of moduli}
Take $A=B=X^{0.347}$ and $Y=X^{0.306}$. Two applications of
Poisson summation at $q$ near $X^{0.50001}$ give frequencies
of size about $X^{0.15301}$ each. Their product varies in an
interval of length about $X^{0.30602}$, and the denominator
has length $Y$. Both lengths are below $q^{5/8}$ and above
$q^{3/5}$. The unknown class enters the unit $a$ in
\eqref{eq:bilinear}, so the argument allows the class to change
with $q$. The complete matrix bound alone would cost about
$\sqrt X$ per modulus, whereas $X/q$ is about $X^{0.49999}$.
For the first line of Theorem~\ref{th:decimal} the saving in
the norm must cover this difference, even before turning
smooth weights into the domains of \eqref{eq:sharp}.

The application concerns one class of convolutions arising in
decompositions of the von Mangoldt function, as in
Heath-Brown's identity \cite{HB}. It leaves out, for example,
three equal lengths $X^{1/3}$ with an arbitrary coefficient on
one variable. A result for the full von Mangoldt function in the
sense of Elliott and Halberstam \cite{EH} would require control
of other configurations as well.

\subsect{Earlier work}
In the product $K_q(axy)$ one can set $y$ equal to the inverse
of a variable in $J$. This transfers the problem to a sum with
one set of inverses. For primes there are results which allow
such sets. Xi \cite[Theorem 1.2]{Xi} treats one arbitrary set
and one set with small additive doubling. For generalized
Kloosterman sums on arbitrary sets see also Xu and Zhang
\cite{XZ}. Fouvry, Kowalski,
Michel and Sawin \cite[Theorem 1.3(2)]{FKMS} allow an arbitrary
set against an interval $n\sim N$, and powers $n^c$ including
$c=-1$. They obtain savings in a range containing the square root.
To compare at longer lengths, for $M=N=q^u$ the second term
of their bound, with parameter $l$, has exponent
\[
           u+\frac{3/4+7/(4l)-2u}{2l}
\]
in front of the product of the two Euclidean norms. At $u=0.55$
this is above $1/2$ for every $l\ge2$, even before imposing
their length conditions. Our use of their stratification theorem
will be on a different family, on three or four parameters.

The distinction between two intervals and an interval paired
with a set of inverses matters for the available product estimates.
See Kowalski, Michel and Sawin \cite[Theorem 1.2]{KMS}, Shkredov
\cite[Section 7]{Shk}, Mili\'cevi\'c, Qin and Wu
\cite[Theorem 1.1]{MQW}, Pascadi \cite[Theorems 1.1 and 1.2]{Pas}
and Blomer and Pascadi \cite[Theorem 1.1]{BP}. In particular the
last authors obtain a saving of $q^{1/32-o(1)}$ at the square root
for two intervals in the kernel
$\sum_w^* e_q(axw+y/w)$ with the indicated primitivity condition.
To apply that interval result directly to \eqref{eq:bilinear}
would require control of the support after inversion.
For squarefree moduli, Section~\ref{sec:shifts} gives a shorter
argument for ratios with arbitrary coefficients on both sides.
At the square root it saves $q^{1/64-o(1)}$ relative to the
complete matrix bound.

For the application in \eqref{eq:discrepancy}, fixing $y$ first
and using Weil after two completions gives the condition
$AB\ge q^{3/2}X^\eps$. Compare the double divisor estimate
in \cite[Lemma 6.4]{May}. When \emph{three} factors have
smooth weights, there are strong results using the structure
of the ternary divisor function, including
\cite[Theorem 1.1 and Section 5]{FKM3} for primes and
\cite[Proposition 5.4]{May} with a further short coefficient and a
factorisation of the modulus. Here the third factor in
\eqref{eq:discrepancy} can be chosen to take absolute values
after the sum over the two smooth variables. The individual
estimate comes from cancellation in the matrix on the two
intervals left by this completion.

At prime powers the divisor problem itself admits strong
estimates by different methods. For two factors see Khan
\cite[Theorem 1.1]{Khan} and Zhong and Zhang
\cite[Theorem 1.1]{ZZ}. A bound for two factors alone can
already be useful with $y$ fixed if the corresponding ranges
of moduli and weights apply. For the convolution of the
constant function with the Hecke eigenvalues of a holomorphic
cusp form, Wang and Zhu \cite[Theorem 1.1]{WZ} reach level
$1/2+7/458-\varepsilon$ for powers of a fixed odd prime.

Throughout, $q^{o(1)}$ in an upper bound allows a factor
$O_\epsilon(q^\epsilon)$ for every fixed $\epsilon>0$, and
likewise with $X$ in place of $q$. Fixed moment orders and
fixed positive margins in inequalities between exponents can
enter these constants.

\section{The four frequencies and the size of the saving}\label{sec:method}

Take $q$ prime for a first example. Restrict both variables
to intervals of length about $q/H$. The fourth moment of the
singular values after restriction will use four frequencies
of size $H$. Our task is to save a power on a sum of about
$H^4$ terms of bounded size, apart from two explicit diagonals.
We give two ways to do this.

A short translation of one frequency provides a fifth
variable. With four free parameters the complete sums
governing the moment cost $q^2$ generically. Thus we will need
\begin{equation}\label{eq:heuristic}
                    H^5>q^2
\end{equation}
with a power to spare. This leads to lengths below $q^{3/5}$.
There is a second possibility. We can make one frequency
shorter than the other three by a small power of $q$ and
use it as the step of a translation. By homogeneity, after
division by the step we now have only three free parameters,
and a generic cost of $q^{3/2}$. The volume condition becomes
\begin{equation}\label{eq:heuristic3}
                          H^4>q^{3/2}.
\end{equation}
It gives lengths below $q^{5/8}$. For example, intervals of
length $q^{0.61}$ leave $H^4$ of order $q^{1.56}$, whereas
$H^5$ would be only of order $q^{1.95}$. We first give the
trace calculation common to the two arguments.

\subsect{A weighted fourth moment}
For the cycle of four entries in the case of the product
kernel see \cite[Sections 1.4 and 1.5]{BP} and
\cite[Section 6]{Bian}. Here the reciprocal in the second
variable changes the sum after completing that cycle.

Use integer centres $x_0,y_0$. For $H$ a positive integer put
\[
  W_H(x)=\frac{1}{H^2}\left|\sum_{i=1}^H e_q(ix)\right|^2
        =\sum_h w_H(h)e_q(hx),\qquad
  w_H(h)=H^{-1}(1-|h|/H)_+.
\]
We have $0\le W_H\le1$ and $W_H(x)\gg1$ for $|x|\le q/(4H)$
by the sine formula. Use the same definition with a second
integer $K$ for the denominator interval. Let $W,V$ denote
diagonal multiplication by $W_H(x-x_0),W_K(y-y_0)$,
respectively. If $I,J$ lie in the two indicated ranges about
their centres, projection and multiplication by the restricted
inverse square roots give
\begin{align}
  \|\AAa_{I,J}\|_\op^4
   &\ll \|W^{1/2}\AAa V^{1/2}\|_\op^4
     \le\tr\big((\AAa^* W\AAa V)^2\big) \notag\\
   &= \sum_{h,g,k,l} w_H(h)w_H(g)w_K(k)w_K(l)
      e_q(-x_0(h+g)-y_0(k+l))\, T_q(h,g,k,l).
                         \label{eq:fourth}
\end{align}
Here the inequality bounds the fourth power of the largest
singular value by the sum of all the fourth powers. Since
$\AAa$ is real, expansion gives
\begin{align}
 B_h(y,z)&=\sum_{x\bmod q}
               \AAa(x,y)\overline{\AAa(x,z)}e_q(hx),\label{eq:bh}\\
 T_q(h,g,k,l)&=\st_{y,z\bmod q}e_q(ky+lz)B_h(y,z)B_g(z,y).
                                               \label{eq:tdef}
\end{align}
We retain $a$ as an implicit parameter. The sum over $x$ here
includes all non-units.

For $p^\nu\ppdiv q$, put $m_p=q/p^\nu$. By the Chinese
remainder theorem, the local matrix in \eqref{eq:unitary}
has parameter $a/m_p^2$ modulo $p^\nu$, as is seen by replacing
$w$ by $m_p w$ in the local sum. Scaling the four indices of the
matrix cycle simultaneously by a unit leaves its entries
unchanged. Thus $T$ is homogeneous of degree zero in the
frequencies. Taking the unit $-1$ shows that $T$ is real.
We obtain
\begin{equation}\label{eq:crt}
  T_q(h,g,k,l)=\prod_{p^\nu\ppdiv q}
      T_{p^\nu}(h,g,k,l\,;\,a/m_p^2).
\end{equation}
Here we used homogeneity to cancel the common division of
the four frequencies by $m_p$. We retain the original local
parameters when taking any subproduct of \eqref{eq:crt}.
Each local trace is bounded in modulus by $p^\nu$, by writing
it as the trace of a product of contractions using
\eqref{eq:unitary} and the diagonal characters.

\subsect{A first estimate with explicit exponents}
For squarefree $q$, a divisor $d$ can be inserted in the translation to keep the
factors at $p\mid d$ unchanged. It costs a factor $d$ in the
number of available shifts, while reducing the generic cost
from $q^2$ to $(q/d)^2$. With possibly different lengths for
the two intervals, \eqref{eq:heuristic} becomes
\[
                        dH^2K^3>q^2 .
\]
The following theorem includes the cost of taking the moment,
the loss at primes where the geometric argument degenerates,
and the two diagonals.

\begin{thm}\label{th:region}
Let $q\ge2$ be squarefree, $d\mid q$ and $\rho=\log_q d$.
Let $s,t>0$ with $s+t\le1$ and put
\[
 \Lambda=s+t+\min(s,t)>1,\qquad
 |I|\le 2q^{1-s}+1,\qquad |J|\le 2q^{1-t}+1 .
\]
Take $j\ge4$ divisible by four. Put $L=j+1$ for general $J$.
One may use $L=j$ if $J$ lies within distance $q^{1-t}$ of
zero. Choose $\gamma>0$ so that
\begin{align}
 \frac{2L}{2L-1}\le\Lambda,\qquad
   \rho+\gamma&<1-\max(s,t), \notag\\
   \rho+\gamma+2(1-\rho)/j&<t,\qquad
   2s+3t+\rho>2+2(1-\rho)/j .\label{eq:conditions}
\end{align}
For any $1<\lambda\le\Lambda$ put
\begin{equation}\label{eq:b}
 b=\min\left\{
   \gamma\min(s,t)(1-1/\lambda),\
   \frac{2s+3t+\rho-2-2(1-\rho)/j}{2L}\right\}.
\end{equation}
For every unit $a$ one has
\begin{equation}\label{eq:region}
   |\mathcal S_a(\alpha,\beta)|
          \ll q^{1/2-b/4+o(1)}\|\alpha\|_2\|\beta\|_2 .
\end{equation}
For fixed $j$ this is uniform with fixed positive margins in
the strict inequalities of \eqref{eq:conditions} and fixed
positive lower bounds on $s,t$.
\end{thm}

For the example of length $q^{0.55}$ in
Section~\ref{sec:ratios}, take $s=t=0.45$, $j=16$,
$\gamma=0.1$, $\lambda=1.3$, $d=1$. For $(s,t)=(0.25,0.51)$,
giving lengths $q^{0.75},q^{0.49}$, one can take $d=1$ and
$j$ sufficiently large. Taking $s=t=1/3+\eps$ and
$|\rho-1/3|\le\eps/2$ gives the squarefree case with a
divisor near the cube root.

The proof of Theorem~\ref{th:region} occupies
Sections~\ref{sec:local}--\ref{sec:norm}.
The local problem is to separate the translates in $k$
of \eqref{eq:tdef} as $h,g,l$ vary. We first remove two
diagonals at which this function can be large.
In a first convolution of rank eight, twisting cancels
one of two linear phases. The surviving quadratic character
on that line has no invariants. This leads to a second
transform of rank fifteen, with enough local information
to identify the group and the possible isomorphisms. This controls the complete
moments. The last step is to fit a translation into the four
frequency ranges of \eqref{eq:fourth}.

\subsect{From three parameters to arbitrary moduli}
For the second argument we need new local estimates. At
$p^2$, orthogonality leaves a finite set of critical points
off the diagonals. At these points the upper digits of the
parameters see three derivatives. Sections~\ref{sec:critical}
and~\ref{sec:square} give an incidence bound for their sums
from independence of certain algebraic functions of degrees
controlled by a cubic and a quartic. In Section~\ref{sec:three}
we put the prime and square factors together in one moment.
Section~\ref{sec:unequal} uses unequal weights in the trace
to make the short frequency required by \eqref{eq:heuristic3}.

If the step also contains a large divisor, shortening one
frequency can lose too much on a diagonal. In
Section~\ref{sec:lattice} we instead find many small steps
by dividing linear combinations of two frequencies by
auxiliary primes. This is also useful for getting explicit
exponents.

At $p^\nu$ with $\nu\ge3$, the critical values are analytic
functions away from an exceptional set. Their Taylor series
give polynomial phases on progressions. If these prime powers
account for nearly the whole modulus, a mean over dilations
controls the leading coefficients
(Sections~\ref{sec:lift} and~\ref{sec:large}). Otherwise we can
absorb the phases in the moment for the cube-free part.
Section~\ref{sec:mixed} assembles the estimates and proves
Theorems~\ref{th:main} and~\ref{th:factor}. The application
to progressions follows in Sections~\ref{sec:progressions}
and~\ref{sec:cutoffs}. Section~\ref{sec:shifts} returns to
the square root with a different argument.

\section{Two diagonals in the complete trace}\label{sec:local}

Let $k_0$ be a finite field of characteristic $p>15$. We work
over all finite extensions $k_1$ of $k_0$ and write $P=|k_1|$.
A nontrivial additive character $\psi$ on $k_0$ is extended
by the trace. Write $K(c)=P^{-1/2}\sum_{w\ne0}\psi(w+c/w)$,
with $K(0)=-P^{-1/2}$. The definitions
\eqref{eq:unitary}, \eqref{eq:bh} and \eqref{eq:tdef} over
$k_1$ use $P,\psi$ in place of $q,e_q$ and a fixed $a\ne0$.
We write $T$ for the resulting function.

\begin{lem}\label{lem:local}
The function $T$ is real and for $s\ne0$ satisfies
\[
                 T(sh,sg,sk,sl)=T(h,g,k,l).
\]
Uniformly in the field and the parameters,
\begin{equation}\label{eq:diag}
  |T(h,g,k,l)|\ll 1+P\ind_{h=g=k+l=0}
                            +P\ind_{k=l=h+g=0}.
\end{equation}
For $hg\ne0$, put
\[
          u=-a/h,\qquad v=a/g,\qquad C=u-v,\qquad D=u+v .
\]
Then, with all summation variables nonzero in the next display,
\begin{align}
 T^\circ(h,g,k,l)
 &=\frac1P\st_{y,z}\psi\left(ky+lz+C(1/y+1/z)\right)
             K\left(\frac{u^2}{yz}\right)K\left(\frac{v^2}{yz}\right),
                   \label{eq:circ}\\
 T(h,g,k,l)&=T^\circ(h,g,k,l)+O(P^{-1/2}+\ind_{k=l=0}).
                   \label{eq:error}
\end{align}
\end{lem}

We will use the following facts about the rank two Kloosterman
sheaf. With the usual geometric Frobenius convention, the
normalized sheaf on the torus has trace $-K$. It is pure of
weight zero with geometric monodromy $\SL_2$, a single unipotent
block at zero and slope $1/2$ at infinity. Its homographic
projective automorphism group is trivial. See
\cite[Section 3.2 and Proposition 3.7]{FKM} and
\cite[Theorem 1.1 and proof of Proposition 2.3]{FW}. We give further details
on inertia in Section~\ref{sec:convolution}.
In particular, for a bounded list of homographies, if one
occurs an odd number of times, the sum of the product of
the corresponding $K$ over one variable is $O(\sqrt P)$.
This is the rank two case of \cite[Corollary 3.3]{FKM}.
Its geometric argument applies over $k_1$ as well. Distinct
homographies give independent $\SL_2$ factors by the
Goursat--Kolchin--Ribet criterion, and the central $-1$ of
a factor of odd multiplicity excludes invariants. The trace
formula and the weight bound of Deligne
\cite[Theorem 3.3.1]{Del} yield the estimate. The boundedly
many omitted zeros and poles do not matter. One may use
\cite[Theorem 2.2]{FKMS} for this last step on the affine line.
All ranks, numbers of singularities and Swan conductors here
are bounded in terms of the list length, including after
pullback by maps of degree at most two.

\begin{proof}[Proof of Lemma~\ref{lem:local}]
Scaling the four original variables in the definition of $T$
proves homogeneity, since $\AAa$ depends only on a ratio.
The case $s=-1$ also proves reality by conjugation.
Summing first over $x$ in \eqref{eq:bh} gives
\[
 B_h(y,z)=P^{-1}\sum_{w\ne0,-h}
        \psi\left(\frac{a}{wy}-\frac{a}{(w+h)z}\right).
\]
At $h=0$ this is $\ind_{y=z}-P^{-1}$. At $h\ne0$ use
$(w+h)/w$ as the new variable. Restoring and then removing
its missing value $1$ gives
\begin{equation}\label{eq:kernel}
 B_h(y,z)=P^{-1/2}\psi\left(-\frac ah(1/y+1/z)\right)
            K\left(\frac{a^2}{h^2yz}\right)-P^{-1}.
\end{equation}
For $P=p$ and $\psi=e_p$ this is the correlation calculated in
\cite[(4.4) and proof of Lemma A.8]{KSWX}, with arguments
$a/y,a/z,-h$ and division by $p$. In the sign convention of
\cite[Lemma 2.1]{Bian} it reads $C_h(a/y,a/z)=pB_h(y,z)$.
One further estimate will keep the constant in this identity
from appearing in the geometry. For $h\ne0$,
\begin{equation}\label{eq:small}
 \st_{y,z}\psi(ky+lz)B_h(y,z)
     =\sum_{w\ne0,-h}K(ka/w)K(-la/(w+h))\ll\sqrt P .
\end{equation}
For $kl\ne0$ the two homographies have different poles.
If $kl=0$, use $K(0)=-P^{-1/2}$ and Weil.
Expanding $(B_h+P^{-1})(B_g+P^{-1})$ and using
\eqref{eq:small} proves \eqref{eq:error}.

Suppose first $hg\ne0$. In \eqref{eq:circ} put $r=1/(yz)$.
The coefficients of $y$ and $1/y$ in the phase become
$k+Cr$ and $l/r+C$. Thus
\begin{align}
 T^\circ={}&P^{-1/2}\st_r K(u^2r)K(v^2r)
                K\left(\frac{(k+Cr)(l+Cr)}r\right)\notag\\
       &+\sum_{\substack{r\ne0\\k+Cr=l+Cr=0}} K(u^2r)K(v^2r).
                                                    \label{eq:three}
\end{align}
The correction accounts for the complete inner sum $P-1$
instead of $-1$ when both coefficients vanish. It is $O(1)$
except when $k=l=C=0$, where it is $O(P)$.

The first line of \eqref{eq:three} is $O(1)$ throughout.
For $kl\ne0$ the last argument has a simple pole at zero.
Its pullback of the Kloosterman sheaf still has geometric
monodromy $\SL_2$, since the map has degree at most two and
is finite \'etale over a suitable open, and $\SL_2$ is connected.
At zero this pullback has nontrivial projective wild inertia
by the two distinct wild characters on the quadratic cover
in \cite[Theorem 1.1]{FW}. The first two pullbacks are tame
there. The last factor is therefore independent of the other
distinct factors, even if the first two coincide. This gives
the bound by the same criterion and weight estimate. If $kl=0$
and $C\ne0$ the last argument is affine of nonzero slope.
Among three homographies one must occur with odd multiplicity.
If $kl=C=0$ use the value $K(0)$.

Suppose now $h=0$, $g\ne0$. The constant part of $B_0$
is handled by \eqref{eq:small}. The restriction $y=z$ gives,
apart from a bounded term,
\[
   P^{-1/2}\st_y
      \psi\left((k+l)y-\frac{2a}{gy}\right)
                 K\left(\frac{a^2}{g^2y^2}\right).
\]
The degree two pullback is geometrically irreducible of rank
two and remains so after twisting by the displayed character.
Deligne gives $O(1)$. The case $g=0$, $h\ne0$ follows by
interchange. If both vanish, the product of the kernels is
$(1-2/P)\ind_{y=z}+P^{-2}$, giving the first diagonal
in \eqref{eq:diag}.
\end{proof}

Both terms of size $P$ occur. For $h=g=0$ and $k=-l\ne0$
we get $P+O(1)$ directly. For $k=l=0$ and $h=-g\ne0$
the correction in \eqref{eq:three} is the second moment
$\sum_{r\ne0}K(r)^2=P-1-1/P$ by orthogonality.
This explains the need for bounds on the frequency ranges
which are separate from the condition $dH^2K^3>q^2$.

\section{A convolution of rank eight}\label{sec:convolution}

We now have a bounded function to sum away from the diagonals.
For translation in $k$ we need to know how much information
about $h,g,l$ is present in that one-variable function.
Throughout the next two sections assume
\begin{equation}\label{eq:regular}
 p>15,\qquad h g(h-g)(h+g)l\ne0,
       \quad\text{equivalently}\quad uvCDl\ne0 .
\end{equation}
We call the triple $(h,g,l)$ regular at this prime.
Set $t=yz$ in \eqref{eq:circ}. The resulting formula is
\begin{align}
 A(t)&=K(u^2/t)K(v^2/t),\qquad B(s)=\psi(Cs+l/s),\notag\\
 H_l(y)&=P^{-1/2}\st_t A(t)B(y/t),\label{eq:hconv}\\
 T^\circ(h,g,k,l)&=P^{-1/2}\st_y\psi(ky)\psi(C/y)H_l(y).
                                                     \label{eq:ft}
\end{align}
The first convolution separates the variable $k$ from all
three parameters. We shall recover them, up to bounded
multiplicity, from inertia at zero before the last transform.

We use $\overline{\Q}_\ell$ coefficients for $\ell\ne p$,
with a fixed embedding into $\mathbb C$. Constant twists
giving the factors $P^{-1/2}$ use a choice of positive
square root under this embedding. We omit geometrically constant
twists when describing inertia. For an additive character with
phase $f$ write $\LL_{\psi(f)}$ for the Artin--Schreier sheaf.
Let $U_i$ denote a single tame unipotent block of size $i$ and
$\chi_2$ the quadratic character of tame inertia. In local
formulas $[b]_*$ is induction along the power map $w\mapsto w^b$.

\subsect{The factors}
Write $\mathcal U$ for the tensor product of the two pullbacks
of the normalized Kloosterman sheaf in $A$, and $\mathcal V$
for $\LL_{\psi(Cs+l/s)}$. The two minus signs in $A$ cancel.
The sheaf $\mathcal U$ is geometrically irreducible since
$u^2\ne v^2$ gives joint monodromy $\SL_2\times\SL_2$.
It is tame at infinity with type
$U_2\otimes U_2=U_3\oplus U_1$. At zero its description,
in the inverted coordinate $1/t$ at infinity, is
\begin{equation}\label{eq:wildA}
        \bigoplus_{w=C,D} [2]_*\LL_{\psi(2wz)} ,
                   \qquad z^2=1/t .
\end{equation}
Indeed, by \cite[Theorem 1.1]{FW}, the individual pullbacks
on the quadratic cover have phases $\pm2uz,\pm2vz$,
respectively, each with a quadratic Kummer factor. The
Kummer factors cancel in the tensor product. The four phases
are distinct and nonzero. Pairing opposite phases under
$z\mapsto-z$ gives precisely \eqref{eq:wildA}.
Thus the single slope is $1/2$ with rank four. The second
sheaf $\mathcal V$ has rank one and slope one at both ends.
By Grothendieck--Ogg--Shafarevich,
\[
   \chi_c(\GG,\mathcal U[1])=\chi_c(\GG,\mathcal V[1])=2 .
\]
Euler characteristics and isomorphisms below are geometric
unless specified otherwise.

\subsect{The convolution category}
To prove simplicity we compare endomorphisms under multiplicative
middle convolution $\star$. We recall the needed conventions from
\cite[Chapters 2--4, especially pp.~19--23 and 25--26]{Katz}.
Use perverse sheaves on the geometric torus with no shifted
Kummer subobject or quotient. They form a neutral Tannakian
category for $\star$ with unit $\delta_1$ supported at $1$.
Dimension is the Euler characteristic and
$M^\vee=\iota^*D_{\rm V}M$, with $\iota$ inversion and
$D_{\rm V}$ Verdier duality. Simplicity is ordinary perverse
simplicity in this category of representatives. Products of
semisimple objects are semisimple. The convolution $\star$
is the perverse image of the forget-supports map
\[
 R\mu_!(M\boxtimes N)\longrightarrow R\mu_*(M\boxtimes N),
                    \qquad \mu(t,s)=ts.
\]
Both sides are perverse for our inputs. Kernel and cokernel
are negligible, hence successive extensions of shifted
Kummer sheaves, by \cite[Section 2]{RL}. In particular
a nonzero kernel has positive generic rank. Middle convolution
preserves purity with the weights added.

For a multiplicative character $\chi$ over any finite extension
use the Laurent polynomial $P_{M,\chi}(Z)$
of \cite[Proposition 6.1]{RL}. After twisting by $\bar\chi$,
count each tame unipotent block of size $i$ at infinity by
$Z^i$ and each such block at zero by $Z^{-i}$. Choose the
constant coefficient so that $P_{M,\chi}(1)=\chi_c(\GG,M)$,
where the right side denotes the Euler characteristic.
For pure inputs defined over a finite field the proposition gives
\begin{equation}\label{eq:poly}
             P_{M\star N,\chi}=P_{M,\chi}P_{N,\chi}.
\end{equation}
These polynomials are additive on direct sums. All coefficients
are nonnegative on our semisimple objects. For the constant
coefficient it suffices to check a simple object after the
character twist. A punctual simple gives $1$. Otherwise write
it as $\mathcal L[1]$ for an irreducible middle extension on
the torus. The sum of the invariant spaces at the two ends
injects into $H_c^1(\GG,\mathcal L)$ by the boundary sequence
of the ordinary direct image on the projective line, since
there are no global sections. The dimension on the right is
the perverse Euler characteristic by \cite[Lemma 2.1]{Katz}.
This proves the assertion.

\begin{lem}\label{lem:simple}
Let $U=\mathcal U[1]$ and $V=\mathcal V[1]$. The object
$U\star V$ is geometrically simple for every regular triple.
\end{lem}
\begin{proof}
Both inputs are simple and of positive Tannakian dimension.
By rigidity, with $E_U=U\star U^\vee$ and
$E_V=V\star V^\vee$, we have
\[
       \dim\End(U\star V)=\dim\Hom(E_U,E_V).
\]
Each of $E_U,E_V$ contains the unit once. From
\eqref{eq:poly} and the local data above,
\[
 P_{E_U,1}=(Z^3+Z)(Z^{-3}+Z^{-1})=Z^2+2+Z^{-2},
               \qquad P_{E_V,\chi}=4\quad\text{for all }\chi.
\]
After removal of the unit, any common simple constituent $M$
must have $P_{M,1}=1$. Indeed the polynomials of such
constituents are constant by the second formula, and only one
unit of constant coefficient remains in the first. Consequently
$M$ has Tannakian dimension one. In addition $P_{M,\chi}$ is
constant for every $\chi$. This excludes all tame parts at zero
and infinity. The tame characters in question are of finite
order by local quasi-unipotence for $E_V$, so they can be
detected over finite extensions.

If $M$ had positive generic rank it would be totally wild at
both ends. Each Swan conductor would be a positive integer,
so the perverse Euler characteristic would be at least two by
Grothendieck--Ogg--Shafarevich, including any nonnegative
contributions from interior singularities. Thus $M=\delta_b$
for some $b$ on the geometric torus. Its occurrence in $E_V$
would give $\delta_b\star V\simeq V$ by adjunction and simplicity.
This replaces $Cs+l/s$ by $Cs/b+lb/s$. For $b\ne1$ the
difference has a simple pole, hence defines a geometrically
nontrivial Artin--Schreier character. The case $b=1$ was
already removed. We have proved that $\dim\End(U\star V)=1$,
which suffices by semisimplicity.
\end{proof}

\subsect{Rank, signs and inertia}
On a fibre $y\ne0$, the sheaf in the convolution with compact
supports is $\mathcal U(t)\otimes\mathcal V(y/t)$ before
shifts. It has slope one and rank four at both ends because
the slopes of $\mathcal U$ are strictly smaller than one.
Its compactly supported cohomology is concentrated in degree
one and has dimension eight. Hence the compact convolution
has stalks of dimension eight in degree $-1$ only.
At infinity, \eqref{eq:poly} for the middle convolution gives
\[
                      (Z^3+Z)\cdot 2=2Z^3+2Z .
\]
This already accounts for eight dimensions of tame inertia.
Thus the middle convolution has generic rank at least eight.
It is a quotient of the compact convolution and every nonzero
negligible kernel would lower the rank. The two coincide.
By Lemma~\ref{lem:simple} the result is a simple middle extension.
Its constant stalk rank shows that it is lisse on the torus.

Denote the underlying lisse sheaf, after division by $\sqrt P$
in the trace, by $\HH_l$. It is pure of weight zero by purity of
the middle convolution or by purity of the fibre cohomology
without boundary invariants. Its trace is $-H_l(y)$ from
\eqref{eq:hconv}, the minus sign coming from degree one.
Its full inertia at infinity is
\begin{equation}\label{eq:hinf}
                     U_3^{\oplus2}\oplus U_1^{\oplus2}.
\end{equation}
At zero we need the individual characters. Use the inverted
base coordinate $s=1/y$ and consider infinity in $s$.
Inverting both inputs changes the first to \eqref{eq:wildA}
at infinity and the second to $\LL_{\psi(ls+C/s)}$.
The local convolution decomposition \cite[Theorem 4.1]{RL}
has two contributions for each $w=C,D$. They are
\begin{equation}\label{eq:hinertia}
 \begin{split}
   &[3]_*\left(\LL_{\psi(3(w^2l)^{1/3}z)}
                          \otimes\chi_2\right),\qquad z^3=s,\\
   &\LL_{\psi(-w^2s/C)}\otimes\chi_2 .
 \end{split}
\end{equation}
Here is the computation, including the character in the
second line which will be important after twisting.
\begin{enumerate}
\item For $(\infty,\infty)$ take $(a,b,d,e)=(2,1,1,1)$
in the notation of \cite[Theorem 1]{RLE}. The reduced
Laurent polynomial is $2wx+lx^{-2}$. The critical points
satisfy $x^3=l/w$ and the critical values are
$3(w^2l)^{1/3}$ up to cube roots of unity. They give a
single induced term of rank three.
\item For $(0,\infty)$ put the factor coming from $C/s$
first. Use $(a,b,d,e)=(1,2,1,1)$ in
\cite[Theorem 2]{RLE}. Now $bd-ae=1$ and the polynomial
is $Cx^{-2}+2wx^{-1}$. Its critical point is $-C/w$
and its critical value is $-w^2/C$. This gives rank one.
\end{enumerate}
The phases used in both input representations have only
one positive degree term, so the critical points are constant
in the lifted calculation of \cite{RLE}. In each case the
input tame twists are trivial and the factor $\chi_2^{de}$
is $\chi_2$. The integers in the coprimality hypotheses,
including $bd+ae$ or $bd-ae$, are prime to $p$. The two
ranks for each $w$ total eight over the two values of $w$,
accounting for the full representation.

\begin{lem}\label{lem:recover}
Put
\[
       \JJ=\HH_l\otimes\LL_{\psi(C/y)},\qquad
       F=C-D^2/C=-4uv/C .
\]
The sheaf $\JJ$ is geometrically irreducible, with
\eqref{eq:hinf} at infinity. At zero its slopes are one with
multiplicity seven and zero with multiplicity one. The tame
line is quadratic. For fixed $a,\psi$, the geometric
isomorphism class of $\JJ$ determines $(h,g,l)$ up to at most
four choices among regular triples.
\end{lem}
\begin{proof}
Irreducibility follows from Lemma~\ref{lem:simple}.
At zero the two terms of rank three in \eqref{eq:hinertia}
acquire the leading phase $Cs$, raising their slopes from
$1/3$ to $1$. The two terms of rank one become
\[
              \chi_2,\qquad \chi_2\otimes\LL_{\psi(Fs)} .
\]
Since $F\ne0,C$, the dimension with slope strictly less than
one after twisting by $\LL_{\psi(-bs)}$ is six at $b=C$,
one at each of $b=F,0$, and zero otherwise. This recovers
$C,F$ and hence $D^2$. There are at most two choices of
$(u,v)$. On the six-dimensional part after removal of $Cs$,
restriction to the cubic cover recovers two sets of
coefficients of linear phases whose cubes are $27C^2l$
and $27D^2l$. Distinct linear coefficients give distinct
characters of wild inertia by the simple pole criterion.
As $C^2\ne D^2$, at most two choices of $l$ remain.
The map from $(h,g)$ to $(u,v)$ is invertible.
\end{proof}

\section{The group of the last transform}\label{sec:monodromy}

Extend $\JJ$ of Lemma~\ref{lem:recover} by zero across zero.
This is the middle extension because the only tame line is
quadratic. Let $\FF$ be its normalized Fourier transform in
the variable $k$, using the perverse shifts and writing $\FF$
for the underlying sheaf. We take the sign of the kernel to be
$\psi(ky)$ as in \eqref{eq:ft}.

\begin{prop}\label{prop:so}
For a regular triple the sheaf $\FF$ is geometrically irreducible
of rank fifteen, lisse and pure of weight zero on $\GG$ and
with trace $T^\circ(h,g,k,l)$ there. Its geometric monodromy
is $\SO_{15}$ in the standard representation. Its only finite
singularity is zero, with unipotent inertia
\begin{equation}\label{eq:jordan}
              U_4^{\oplus2}\oplus U_2^{\oplus2}\oplus U_1^{\oplus3}.
\end{equation}
All slopes at infinity are strictly less than one.
\end{prop}

\begin{proof}
\emph{The local data.}
By Laumon's Fourier equivalence
\cite[Theorem 1.3.2.3 and Corollary 1.3.2.4]{Lau},
the resulting perverse object is geometrically simple.
It is nonpunctual since the inverse transform of a punctual
simple has rank one. It is therefore the middle extension of
an irreducible local system on a dense open, with the perverse
shift. Its restriction to the torus remains the middle
extension from a dense open there, hence is simple.
On the torus of $k$ this transformation
is multiplicative convolution with compact supports of
$\iota^*\JJ[1]$ with $\LL_{\psi(t)}[1]$, up to normalization.
Indeed, taking $t=1/y$ gives the phase $k/t$, as in
\cite[formula (1) after Theorem 4.1]{RL}.

At $t=0$ on a fibre with $k\ne0$, the slope is one with
rank eight. At infinity there are seven dimensions of slope
one and a quadratic line by Lemma~\ref{lem:recover}.
There are no boundary invariants or coinvariants.
The compactly supported cohomology on this fibre is again
concentrated in degree one, of dimension $8+7=15$.
Thus the restriction of the Fourier transform to the torus
is simple of this rank, with constant stalk dimension, hence
lisse. The negligible kernel of its map to the middle
convolution is zero since a simple negligible object would
have generic rank one. Purity follows as before.
The minus sign in the trace of $\HH_l$ cancels the one from
the last degree one cohomology. This gives
\eqref{eq:ft} exactly on the torus.

For the trivial character the polynomials of the two inputs
are
\[
                        2Z^{-3}+2Z^{-1}+3,\qquad Z^{-1}.
\]
Indeed inversion interchanges the ends, the Euler
characteristic of $\iota^*\JJ[1]$ is seven, and the tame
line at infinity is nontrivial. Their product in
\eqref{eq:poly} gives \eqref{eq:jordan}, filling all fifteen
dimensions at zero. At infinity there is only one wild
contribution in \cite[Theorem 4.1]{RL}, from
$(\infty,\infty)$, since both inputs are tame at zero
and have no singularities on the torus. By
\cite[Proposition 4.4]{RL} the two slope one parts of
ranks seven and one give slope $1/2$ of rank fourteen.
The remaining dimension is tame.

\emph{Orthogonality and the connected component.}
The trace \eqref{eq:circ} is real on every extension by
$(y,z)\mapsto(-y,-z)$. Purity of weight zero gives equality
of the traces of $\FF$ and its dual. By Chebotarev and
irreducibility this gives a geometric self-duality.
In odd dimension the resulting nondegenerate form is symmetric.
Write $G$ for the geometric monodromy group acting on the
fifteen-dimensional space $W$. It is reductive by irreducibility.
The determinant character is unramified at zero by
\eqref{eq:jordan}. It takes values in $\{1,-1\}$, so is tame
at infinity. It is trivial since the geometric affine line
has no nontrivial connected finite cover tame at infinity,
by Riemann--Hurwitz. Thus $G\subset\SO(W)$.

The isotypic components for $G^\circ$ are permuted transitively
by $G$, with permutation degree at most fifteen. Inertia at
zero acts trivially on these components, since a unipotent
element in characteristic zero belongs to the identity
component. Inertia at infinity acts tamely on the components
since $p>15$. The same affine line argument shows there is
only one component. The multiplicity of the irreducible
$G^\circ$-module then divides every block multiplicity in
\eqref{eq:jordan}, hence divides both two and three.
Thus $G^\circ$ acts irreducibly. Its connected centre acts
by scalars preserving the form and is trivial. In particular
$G^\circ$ is semisimple.

\emph{Excluding a product.}
If the simply connected cover had more than one simple factor,
we would have a tensor product of dimensions three and five.
Lift the unipotent element of \eqref{eq:jordan} to a unipotent
element of the cover. Neither component is trivial by the
block multiplicities. In a tensor product of two single
blocks of sizes $b,c$ the largest block has size $b+c-1$
and occurs once, by the Clebsch--Gordan rule. If the
three-dimensional component has type $U_2\oplus U_1$, the
five-dimensional one would require two blocks of size three.
If the former is $U_3$, the latter must be
$U_2^{\oplus2}\oplus U_1$, and the $U_1$ produces a block of
size three, absent in \eqref{eq:jordan}.

\emph{The simple possibilities.}
A maximal torus has rank at most seven since it acts
faithfully in $\SO_{15}$. We use the classification of
simple Lie algebras and the Weyl dimension formula
\cite[Lectures 18--20 and 24]{FH}. For highest weight
$\lambda$ and half-sum $\rho_W$ of the positive roots it gives
\[
  \dim V_\lambda=\prod_{\alpha>0}
  \frac{\langle\lambda+\rho_W,\alpha^\vee\rangle}
       {\langle\rho_W,\alpha^\vee\rangle}.
\]
Thus dimensions increase with each fundamental weight
coefficient. The self-dual irreducibles of dimension fifteen,
up to isogeny, are
\[
 \begin{array}{c|ccc}
       \text{type} & A_1&A_3&B_7\\ \hline
       \text{module}& \Sym^{14}&\text{adjoint}&\text{standard}.
 \end{array}
\]
Here are details on the size cutoff.
\begin{itemize}
\item In $A_2$ self-dual dimensions are cubes $(i+1)^3$.
In $A_3$ the middle fundamental weight and its double
give $6,20$, and the outside pair gives $15$. In $A_r$
for $r\ge4$ a middle self-dual fundamental, when present,
has dimension at least $20$. A pair of dual fundamental
weights of indices $i,r+1-i$, $i\le(r+1)/2$, gives
$\binom{r+1}{i}^2-\binom{r+1}{i-1}^2\ge (r+1)^2-1$.
\item In $B_2=C_2$ the nontrivial dimensions below sixteen
are $4,5,10,14$. For $C_3$ the fundamental dimensions
are $6,14,14$ and the smallest dimension at total
coefficient two is $21$. In $C_r$ for $r\ge4$ the nonstandard
fundamentals have dimensions
$\binom{2r}{i}-\binom{2r}{i-2}\ge27$.
The double of the standard weight gives $r(2r+1)$.
\item In $B_r$ for $r\ge3$ and $D_r$ for $r\ge4$,
the nonstandard exterior fundamentals have dimension at
least $21$. The spin dimensions are powers of two.
Only $B_3$ and $D_4$ have spin or half-spin dimensions
below sixteen in these ranges. Doubles and pairs of the
small fundamentals have dimensions at least $27$ there.
The traceless symmetric square of the standard module
also has dimension at least $27$.
\item In exceptional types the only nontrivial dimensions
below sixteen are $7$ and $14$ in $G_2$.
\end{itemize}
In $\Sym^{14}$ a nontrivial unipotent has one block of
size fifteen. In the adjoint of $\SL_4$ its largest block
has odd size $2i-1$, where $i$ is the largest size on the
standard space, by the tensor product rule and removal of
the scalar line. This leaves the standard representation
of $\SO_{15}$. We have shown $G^\circ=\SO_{15}$ and hence
$G=\SO_{15}$.
\end{proof}

\subsect{Which translates can depend on one another?}
Use quadruples $\mathbf x=(r,h,g,l)$ with regular triple
and write
\[
        L_{\mathbf x}(z)=T(h,g,r+z,l).
\]
Call two quadruples partners if the sheaves of
Proposition~\ref{prop:so}, translated by their respective
$r$'s, are geometrically isomorphic on a common dense open.
This includes equality of the quadruples.

\begin{cor}\label{cor:partners}
For fixed $a,\psi$, each quadruple has at most four partners.
For any list $\mathbf x_1,\ldots,\mathbf x_b$ we have
\begin{equation}\label{eq:partners}
       \sum_z\psi(cz)\prod_{i=1}^b L_{\mathbf x_i}(z)
                              \ll_b\sqrt P
\end{equation}
if $c\ne0$, or if some index has no partner among the other
indices.
\end{cor}
\begin{proof}
The sole finite singularity fixes $-r$. With $r$ fixed,
an isomorphism extends to the middle extensions on the line,
and Fourier inversion gives an isomorphism of the two
$\JJ$. Lemma~\ref{lem:recover} bounds the number of partners.

Work first with the translated sheaves on the complement of
their finite singularities. For $c\ne0$ the product before
the twist has all slopes less than one at infinity, since
each factor does. Tensoring by the additive character of
slope one excludes geometric invariants. For $c=0$ consider
the joint geometric group inside a product of $\SO_{15}$'s.
Its identity component projects onto each factor since these
are connected. A connected subdirect product of simple
adjoint groups is a product of diagonals up to automorphisms.
Indeed the simple ideals of its Lie algebra which map
nontrivially onto any one factor must map isomorphically
onto it, and there is exactly one such ideal for each
factor. The group is determined by its Lie algebra here.
Type $B_7$ has no outer automorphisms. A diagonal in two of
the factors is its own normalizer in that product, since
the centre is trivial. Hence a diagonal relation on the
connected component forces an isomorphism of the full
geometric representations. The factor at an index without
a partner therefore acts independently. Its standard
representation has no invariants.

In each case the same exclusion holds for coinvariants,
and the trace formula gives \eqref{eq:partners} for the
sheaf traces by Deligne. The conductor bound depends only on
$b$, by Proposition~\ref{prop:so}. By \eqref{eq:error} the
individual traces differ from $L_{\mathbf x_i}$ by
$O(P^{-1/2})$ on the open set, since $l\ne0$. All functions
are bounded there, and Lemma~\ref{lem:local} also bounds the
terms at the at most $b$ missing points. This proves the
claim for the original complete trace.
\end{proof}

\section{Complete moments on a space and a hyperplane}\label{sec:complete}

The parameters of Corollary~\ref{cor:partners} were fixed
while $z$ varied. In the short sums we can average over
these parameters, but $z$ runs over only a few integers.
We exchange their roles in a high moment. The mechanism
is that of \cite[Sections 8 and 9]{FKMS}. Besides the
four-parameter family and its sections we treat a simpler
pair of Kloosterman sums to be used in Section~\ref{sec:shifts}.

Let $d_0$ denote the number of parameters. For $d_0=4$ the
family $L_{\mathbf x}(z)$ is the one just used, on the open
set of $\mathbf x=(r,h,g,l)$ given by \eqref{eq:regular}.
We also use $d_0=3$, by restricting the same quadruple to
any affine hyperplane in the four parameters. We take one
equation defined over the base field with a nonzero vector
of coefficients, retaining the regularity conditions. Each
quadruple still has at most four partners on this subset.
For $d_0=2$, fix nonzero $a,b$ and use
\begin{equation}\label{eq:pairfamily}
 L_{\mathbf x}(z)=K\left(\frac{a(r+z)}s\right)
                  K\left(\frac{a(r+z)}{s+b}\right),
   \qquad \mathbf x=(r,s),\qquad s(s+b)\ne0.
\end{equation}
Parameters and sums in this section are over $k_1$ as in
Section~\ref{sec:local}. The pair family satisfies the
conclusion of Corollary~\ref{cor:partners} if the partners
of $(r,s)$ are taken to be $(r,s')$ with
$s'-s\in\{0,b,-b\}$ in the open set. Indeed the two
affine maps have the same root and distinct slopes. If an
index has no partner, either of its maps occurs just once.
Use \cite[Corollary 3.3]{FKM} with the geometric argument
already recalled, or for nonzero twist use slopes below one
at infinity. All these estimates are uniform as $a,b$
vary through nonzero values.

\subsect{The extra equation}
For an untwisted moment we will need all tuples of shifts.
For the maximum over an additive twist we can integrate first.
The resulting equality between two sums of shifts saves the
factor lost in going from the integral to the maximum.
It is important to stratify the complete sum on the space
defined by the equality itself. For the use of an integrated
twist in a trace moment for balanced products see
\cite[Sections 7 and 8]{Div}.

Take $\tau=0$ or $1$, $j$ a positive multiple of $d_0$, and put
\[
                       n=j/d_0,\qquad L=j+\tau.
\]
Let $E_0=\Aaff^{2L}$ and let $E_1$ be the hyperplane
\begin{equation}\label{eq:plane}
              v_1+\cdots+v_L=v_{L+1}+\cdots+v_{2L}.
\end{equation}
Use the first $2L-1$ coordinates to identify $E_1$ with
affine space. On $E_\tau$ put
\[
       \Sigma(\mathbf v)=
         \sum_{\mathbf x}\prod_{i=1}^{2L}L_{\mathbf x}(v_i),
\]
where the parameter sum is over the appropriate open set.

\begin{lem}\label{lem:complete}
For both families, uniformly over all finite extensions,
\begin{equation}\label{eq:swapped}
         \sum_{\mathbf v\in E_\tau(k_1)}
               |\Sigma(\mathbf v)|^{2n}\ll_j P^{3L-2\tau}.
\end{equation}
On the affine space $E_\tau$ there are nested closed sets
$Z_0=E_\tau\supseteq Z_1\supseteq\cdots\supseteq Z_{d_0}$
of degree bounded in terms of $j$, with
$\operatorname{codim}Z_i\ge ni$, such that
\begin{equation}\label{eq:strata}
         |\Sigma(\mathbf v)|\ll_j P^{(d_0+i)/2}
             \qquad(\mathbf v\in Z_i\setminus Z_{i+1}).
\end{equation}
Here $Z_{d_0+1}=\varnothing$ and the estimates hold at the
points over each extension.
\end{lem}
\begin{proof}
For a list $\mathbf x_1,\ldots,\mathbf x_{2n}$ define
\[
     R(c)=\sum_z\psi(cz)\prod_{b'=1}^{2n} L_{\mathbf x_{b'}}(z).
\]
Since these functions $L$ are real, expansion and exchange
of summations give the left side of \eqref{eq:swapped} as
the sum over lists of $|R(0)|^{2L}$ if $\tau=0$, or of
$P^{-1}\sum_c|R(c)|^{2L}$ if $\tau=1$ by orthogonality.
Terms with the square root bound cost
$O_j(P^{2nd_0+L})$ altogether. The only possible exceptions
have $c=0$ and every index partnered with another index.
The graph of partnerships then has at most $n$ components.
Choose one tuple per component and follow a spanning tree,
using the bounded number of choices at each edge. There
are $O_j(P^{nd_0})$ such lists. By the trivial bound for
$R(0)$ the total is
\[
        O_j\left(P^{2nd_0+L}+P^{nd_0+2L-\tau}\right)
                          = O_j\left(P^{3L-2\tau}\right).
\]

We give the details needed for applying the stratification
theorem uniformly. In \cite[Theorem 2.4]{FKMS}, for a trace
function of a complex mixed of integral weights with
$2n$-th moment $O(P^{A_0})$ on every extension, the locus
required for size $P^{w/2}$ can be taken closed of dimension
at most $\lfloor A_0\rfloor-nw$. More precisely the upper
bound off that locus is $O(P^{(w-1)/2})$. The degree and
constants are bounded in terms of the ambient dimension and
the complexity of the complex.

In the present case the required trace function is exactly
$\Sigma$, including the terms with zero arguments. For
\eqref{eq:pairfamily} open both sums defining $K$, using
nonzero summation variables and the normalization $P^{-1}$.
For $d_0=3,4$ use the definitions
\eqref{eq:unitary}, \eqref{eq:bh} and \eqref{eq:tdef}, with
negative phases for conjugation. This uses a factor $P^{-4}$
per $T$ and no restrictions on either of the two variables
of type $x$ in \eqref{eq:bh}. Products are represented by
independent summation variables. Impose the open conditions
by adjoining inverse variables with equations $z z'=1$.
For $d_0=3$ also impose the affine equation on the
parameters of the summation.
After eliminating $v_{2L}$ if $\tau=1$, this is a sum of an
additive character of a polynomial over the fibres of an
affine projection from a closed algebraic set, with a Tate
twist for normalization. All ambient dimensions, numbers of
equations and degrees are bounded in terms of $j$.

The pullback of the Artin--Schreier sheaf followed by compact
pushforward therefore gives the stated trace by the trace
formula. It is mixed of integral weights, by the weight
theorem, and has bounded complexity by
\cite[Theorem 6.8 and Proposition 6.21]{QST} applied to
the polynomial and the projection. The initial rank one
sheaf on the line has bounded complexity by
\cite[Corollary 7.4]{QST}. In particular we need no sheaf
with unspecified values on the complement of an open set.

Use \eqref{eq:swapped} with $A_0=3L-2\tau$ and take $w=d_0+i$
for $1\le i\le d_0$. The dimension bound becomes
\[
            3L-2\tau-n(d_0+i)=2L-\tau-ni .
\]
This gives \eqref{eq:strata}, with the trivial estimate
$O_j(P^{d_0})$ on the last closed set.
\end{proof}

\section{Short sums for a squarefree modulus}\label{sec:boxes}

We need a count for simultaneous conditions on a box which
can be much shorter than the modulus. The equations need
not be the same at different primes. We adapt the argument
of \cite[Lemma 3.2]{Bal} for a fixed list of equations to
varying local conditions and a variable grid scale.

\begin{lem}\label{lem:box}
Let $m$ be squarefree and $0\le\kappa\le1$. For each $p\mid m$
let $Y_p\subset\Aaff^b_{\overline{\F}_p}$ be closed of total
degree at most $D_0$ and codimension at least $c_p$.
If each interval $I_i$ contains $V_i\ge m^\kappa$ integers,
the number of vectors in $\prod_{i=1}^b I_i$ which reduce
into $Y_p$ at each $p\mid m$ is at most
\begin{equation}\label{eq:boxcount}
             m^{o(1)}\prod_{i=1}^b V_i
                             \prod_{p\mid m}p^{-\kappa c_p}.
\end{equation}
The constants depend only on $b,D_0$ and the exponent
allowed in $m^{o(1)}$.
\end{lem}
\begin{proof}
For each closed set we give a cover by a bounded number
of pieces. On each piece at least $c_p$ of the coordinates
have a bounded number of possibilities once the preceding
coordinates have been fixed. The same order of coordinates
is used at every prime.

Work over an algebraically closed field and induct on $b$,
taking irreducible components first. For dimension zero
the assertion follows from the degree bound. Let $Y$ have
dimension $e>0$ and $Z$ be the closure of its projection
onto the first $b-1$ coordinates. Linear projections do not
increase the degree. If $\dim Z=e-1$, induction on $Z$
already supplies $b-e$ constrained coordinates. Otherwise
$\dim Z=e$. Choose $e$ algebraically independent coordinates
on $Z$. The closure of the projection of $Y$ onto these
and the last coordinate is an irreducible hypersurface of
bounded degree. Its equation involves the last coordinate,
with leading coefficient nonzero on a dense open of $Z$.
There the last coordinate has a bounded number of choices,
and induction on $Z$ supplies $b-1-e$ other constraints.
On the zero set of the leading coefficient in $Z$ the
dimension is at most $e-1$ and the total degree is bounded
by B\'ezout. Induct on this closed subset instead.
This proves the assertion, including $Y$ equal to the full
space by taking no constraints.

Choose a piece for each $p$, at a cost of $m^{o(1)}$ since
$C^{\omega(m)}=m^{o(1)}$ for fixed $C$. Here $\omega(m)$
counts the distinct prime factors. For coordinate $i$ let
$m_i$ be the product of those primes which constrain it.
The Chinese remainder theorem leaves at most
$m^{o(1)}(1+V_i/m_i)$ choices given the earlier coordinates.
Now $\min(V_i,m_i)\ge m_i^\kappa$. Multiplying in order
and using $\prod_i m_i\ge\prod_{p\mid m}p^{c_p}$ gives
\eqref{eq:boxcount}.
\end{proof}

\subsect{Maxima in the moment}
Form the product of the local families in
Section~\ref{sec:complete} at $p\mid m$, with the local
parameters allowed to vary. Write $L^{(m)}_{\mathbf x}(v)$
for this product, and sum over $\mathbf x\bmod m$ in the
corresponding open sets at every prime. For $d_0=3,4$
we use only primes $p>15$, allowing the hyperplane in
the case $d_0=3$ to vary from prime to prime. In the pair case we allow also
$p\le15$ or $p\mid b$, still with the unit restrictions
on $s,s+b$. Let $B_m=1$ for $d_0=3,4$ and
$B_m=(m,b)$ for $d_0=2$, with $b$ now an integer.

\begin{prop}\label{prop:moment}
Let $m$ be squarefree, $j$ a positive multiple of $d_0$,
$L=j+\tau$, $\tau=0$ or $1$, and $V$ an integer satisfying
$V\ge m^{d_0/(2j)}$. Then
\begin{equation}\label{eq:moment}
  \sum_{\mathbf x\bmod m}
     \sup_{I,\alpha}\abs{\sum_{v\in I}
                L^{(m)}_{\mathbf x}(v)e(\alpha v)}^{2L}
     \ll_j (2mV)^{o(1)} B_m m^{d_0/2} V^{2L}.
\end{equation}
Here $I$ ranges over integer intervals in $[1,V]$.
For $\tau=0$ take only $\alpha=0$, and for $\tau=1$ take
all $\alpha\in\R$.
\end{prop}
\begin{proof}
First sum the absolute values of the complete coefficients
over $\mathbf v\in[1,V]^{2L}$, imposing \eqref{eq:plane}
as an integer equality if $\tau=1$. The complete
coefficient is the product of the local $\Sigma(\mathbf v)$
by the Chinese remainder theorem. At each prime where
Lemma~\ref{lem:complete} applies, separate the possibilities
$Z_i\setminus Z_{i+1}$. On one such part the extra cost
over $p^{d_0/2}$ is $O_j(p^{i/2})$. Use
Lemma~\ref{lem:box} on the $2L-\tau$ free coordinates with
$\kappa=d_0/(2j)=1/(2n)$, dropping the interval condition
on the eliminated coordinate. Codimension $ni$ pays for
$p^{i/2}$. There are at most $m^{o(1)}$ choices of the
indices across primes. For pairs at the other primes the
trivial $O_j(p^2)$ in place of $O_j(p)$ accounts for $B_m$
and an absolute factor from $p\le15$. We have shown
\begin{equation}\label{eq:abscomplete}
     \sum_{\mathbf v\in E_\tau(\Z)\cap[1,V]^{2L}}
       \abs{\prod_{p\mid m}\Sigma_p(\mathbf v)}
           \ll_j (2m)^{o(1)}B_m m^{d_0/2}V^{2L-\tau}.
\end{equation}

For $\tau=0$, decompose an interval into $O(\log(2V))$
dyadic intervals using a covering power of two and zero
extension. H\"older bounds its $2L$-th power by a logarithmic
factor times the sum over all dyadic intervals of the
corresponding powers. At each scale the intervals are
disjoint. Thus after expanding the powers and summing first
over $\mathbf x$, each tuple of indices occurs at most once
at that scale in \eqref{eq:abscomplete}.

For $\tau=1$, the maximum over $I$ costs at most a factor
$O(\log(2V))$ on the original sum, by convolution in $\alpha$
with the Dirichlet kernel of $I$ and its $L^1$ bound.
Put $R_{\mathbf x}(\alpha)=\sum_{v=1}^V
L^{(m)}_{\mathbf x}(v)e(\alpha v)$. The polynomial
$R_{\mathbf x}^L$ has at most $LV+1$ frequencies. By Cauchy
and Parseval,
\[
  \sup_\alpha |R_{\mathbf x}(\alpha)|^{2L}
         \le(LV+1)\int_0^1 |R_{\mathbf x}(\alpha)|^{2L}\dd\alpha .
\]
Expanding the integral imposes \eqref{eq:plane} over the
integers. Sum over $\mathbf x$ before taking absolute values
and apply \eqref{eq:abscomplete}. Its factor $V^{2L-1}$
compensates for the passage to the maximum.
\end{proof}

\section{The four-parameter estimate at squarefree moduli}\label{sec:norm}

We prove Theorem~\ref{th:region}. Use \eqref{eq:fourth} with
\[
           H=\lfloor q^s/5\rfloor,\qquad K=\lfloor q^t/5\rfloor .
\]
For large $q$ we have the needed lower bounds for the
weights on $I,J$ using integer centres, including the
possible rounding by one. In the case $L=j$ take $y_0=0$.
We must bound the trace by $q^{-b+o(1)}$.
For any $D\mid q$, let $T_D$ here denote the subproduct
of \eqref{eq:crt} over $p\mid D$, using homogeneity to
remove the common division of the frequencies.

\subsect{Keeping the exceptional local factors}
The trace will use cancellation only at some primes.
We first control the size of the product at all remaining
primes, even when the choice varies with the frequencies.
Write
\[
  \avg F=\frac1{H^2K^2}
       \sum_{\substack{|h|,|g|\le 2H\\|k|,|l|\le2K}}F(h,g,k,l).
\]
We claim that
\begin{equation}\label{eq:lambdabound}
       \avg\, \max_{D\mid q}|T_D|^\lambda\ll q^{o(1)}
                \qquad(1\le\lambda\le\Lambda).
\end{equation}
Use Lemma~\ref{lem:local}, bounding the primes at most fifteen
by a constant. In the resulting product of majorants allow
the term $1$ at every prime and expand. Let $d_1,d_2$
be the coprime divisors carrying the first and second diagonal
conditions in \eqref{eq:diag}. Put $f=d_1d_2$. The first two
choices must satisfy $d_1\mid h$ and $d_2\mid k$.
Then $g,l$ are each fixed modulo $f$. Apart from $q^{o(1)}$
the cost is at most
\begin{equation}\label{eq:dcost}
     f^\lambda
       \left(\frac1{d_1}+\frac1H\right)
       \left(\frac1{d_2}+\frac1K\right)
       \left(\frac1f+\frac1H\right)
       \left(\frac1f+\frac1K\right).
\end{equation}
Put $H_0=\min(H,K)$ and $H_1=\max(H,K)$. For $f\le H_0$
this is $O(f^{\lambda-3})$. The first two parentheses have
product $O(1/f+1/H_0)$. Thus for $H_0<f\le H_1$ we have
$O(f^{\lambda-1}/H_0^2)$, bounded because
$\Lambda\le1+\min(s,t)$. For $f>H_1$ we have
$O(f^\lambda/(H_0^2H_1))$, bounded by $\lambda\le\Lambda$.
The number of divisor choices is $q^{o(1)}$. This proves
\eqref{eq:lambdabound}.

Let $B$ be the product of those primes dividing $q/d$ which
are at most fifteen or divide $hg(h-g)(h+g)l$. Its value is
independent of $k$. For fixed $B$ the proportion of allowed
triples is at most $q^{o(1)}B^{-\min(s,t)}$ by
Lemma~\ref{lem:box} applied to the union of five planes at
each large prime. Here the intervals have sizes at least
a fixed multiple of $q^{\min(s,t)}$, which only changes
the constant in the coordinate count. The small primes
have bounded product. Summing over divisors and applying
H\"older with \eqref{eq:lambdabound}, the part of
\eqref{eq:fourth} with $B>q^\gamma$ is
\begin{equation}\label{eq:bad}
             \ll q^{-\gamma\min(s,t)(1-1/\lambda)+o(1)} .
\end{equation}

\subsect{Translation of the frequency $k$}
Fix a remaining value $B\le q^\gamma$ and put
\[
  D=dB,\qquad m=q/D,\qquad
  V=\lceil m^{2/j}\rceil,\qquad U=\left\lfloor\frac{K}{DV}\right\rfloor .
\]
By \eqref{eq:conditions}, $U$ is at least a fixed positive
power of $q$. Also $4\max(H,K)<m$ and $2HU<m$ since
$s+t\le1$. For each $h$ with this value of $B$ we have
$(h,m)=1$, so $h\ne0$. Average over $1\le u\le U$ with
$(u,mh)=1$. There are at least $Uq^{-o(1)}$ choices by
inclusion-exclusion, using $\varphi(|mh|)/|mh|\gg q^{-o(1)}$
and the divisor bound. We can make this choice after fixing
$h$, since the sum we translate is over $k$.

Replace $k$ by $k+Duv$ in the full integer sum and average
over $1\le v\le V$. In the resulting expression
$|k|\le2K$ and $T_D$ is unchanged. The other factor, by
homogeneity, is
\begin{equation}\label{eq:reduced}
       T_m\left(\frac h{Du},\frac g{Du},
                   \frac k{Du}+v,\frac l{Du}\right) .
\end{equation}
All divisions are modulo $m$. It is a product of the
four-parameter family on the regular sets, because the
regularity condition is homogeneous. The weight
$w_K(k+Duv)$ has supremum and total variation in $v$ both
$O(1/K)$. The extra phase is $e_q(-y_0Duv)$. Partial
summation leaves, up to $O(1/K)$, the maximum in
\eqref{eq:moment}, with $\tau=0$ if $L=j$.

There is at most one representation of the parameters
$(k,h,g,l)/(Du)\bmod m$ by these five integers.
Indeed $hu'\equiv h'u\bmod m$ implies equality over $\Z$
since $2HU<m$ and the original $|h|,|h'|$ are at most $H$.
Both fractions are reduced and the denominators positive.
Thus $h=h'$, $u=u'$, after which each remaining variable is
fixed since $4\max(H,K)<m$.

Set $\mathcal N=UH^2K^2$. The weight of any summand before
the $v$-sum is at most $q^{o(1)}/(\mathcal N V)$ apart from
the factor $|T_D|$, with the variation cost included.
Apply H\"older with exponent $2L$ to the maximum and its dual
exponent to $|T_D|$. Because $2L/(2L-1)\le\Lambda$ we may
use \eqref{eq:lambdabound} on the latter, counting at most
$U$ choices for $u$. Injectivity and \eqref{eq:moment} on
the former give
\begin{align*}
 \frac{q^{o(1)}}{\mathcal N V}
       \mathcal N^{1-1/(2L)}(m^2V^{2L})^{1/(2L)}
   &\ll q^{o(1)}
      \left(\frac{q^{2+2/j}}{D^{1+2/j}H^2K^3}\right)^{1/(2L)}\\
   &\ll q^{-(2s+3t+\rho-2-2(1-\rho)/j)/(2L)+o(1)} .
\end{align*}
Sum this over the $q^{o(1)}$ possible $B$ and add
\eqref{eq:bad}. This is the required bound on
\eqref{eq:fourth}. Taking fourth roots and restoring
$\sqrt q$ from \eqref{eq:unitary} proves \eqref{eq:region}.

At $H=K$ the individual term $h=g=k=l=0$ in
\eqref{eq:fourth} costs about $q/H^4$, but a whole diagonal
in \eqref{eq:dcost} can cost $q/H^3$. For example, take $q$
prime and $h=g=k+l=0$. There is no oscillation from the
centres on this line. This is the origin of the threshold
$H>q^{1/3}$ in the fourth moment approach when a divisor
is available.

\section{The four frequencies at prime powers}\label{sec:critical}

We turn to the second volume condition \eqref{eq:heuristic3}.
To combine different prime powers we need some uniform control
before translating. A pointwise bound on a large open set
would lose the terms near its complement. We prove an absolute
moment on the entire box of frequencies. At prime squares we
also give a sharper bound for use with unequal side lengths.

\subsect{Stationary points}
Let $q=p^\nu$ with $\nu\ge2$ and $p\nmid a$. As in
Section~\ref{sec:local}, sum in $x$ in \eqref{eq:bh} and
use $b\mapsto-b-g$ in $B_g(z,y)$. For $\bfx=(h,g,k,l)$,
$P=(w,b,y,z)$ this gives
\begin{align}
 T_q(\bfx)&=q^{-2}\sum_{P\bmod q}^{\dagger}e_q(f_{\bfx}(P)),
                                             \label{eq:ppphase}\\
 f_{\bfx}(P)&=ky+lz+\frac{a}{y}\left(\frac1w+\frac1b\right)
           -\frac{a}{z}\left(\frac1{w+h}+\frac1{b+g}\right).
                                             \label{eq:ppf}
\end{align}
The dagger requires all denominators to be units. Write
$F=\nabla_P f$, $A=\partial_P F$, and let $N_j$ be the
number of solutions to $F=0$ modulo $p^j$ with these unit
conditions. Write $Q_P$ for the quadratic part of the expansion
of $f$ about $P$, with polar form given by $A(P)$.
Expansions use integral coefficients even at $p=2$,
by geometric series for each reciprocal.

\begin{lem}\label{lem:ppcrit}
For $\nu=2j$,
\begin{equation}\label{eq:evensum}
             T_q(\bfx)=\sum_{P\bmod p^j,\ F(P)=0}^{\dagger}
                      e_q(f(\widetilde P))
\end{equation}
with arbitrary lifts $\widetilde P$. For $\nu=2j+1$,
$|T_q|\le N_{j+1}$ at odd primes and $|T_q|\le4N_j$
at $p=2$.
\end{lem}
\begin{proof}
In the even case write each variable as a lift of a residue
modulo $p^j$ plus $p^j$ times another such residue. Summing
the latter residues gives \eqref{eq:evensum}. In the odd
case do this with the last $j$ digits, leaving the first
$j+1$ digits of each variable. The stationary condition is
still modulo $p^j$. The contribution of a stationary class
modulo $p^j$ is
\begin{equation}\label{eq:odd}
  p^{-2} e_q(f(\widetilde P))
  \sum_{v\in\F_p^4} e_p\left(p^{-j} F(\widetilde P)\cdot v
                                      +Q_{\widetilde P}(v)\right)
\end{equation}
since $3j\ge2j+1$. For odd $p$ its squared modulus is the
number of solutions of $A(\widetilde P)v=-p^{-j}F(\widetilde P)$
modulo $p$. Indeed, open the square using differences.
The inner linear sum restricts the difference to the radical
of the form, on which the quadratic form vanishes. The
remaining sum is the size of the radical if the linear term
annihilates it, and zero otherwise. The solutions are exactly
the lifts to stationary points modulo $p^{j+1}$. Use
$\sqrt m\le m$ for nonnegative integers. At two we use the
trivial bound in \eqref{eq:odd}.
\end{proof}

Set $u=1/w$, $v=1/b$, $t=1+hu$. The first two critical
equations give $z=y/t^2$ and $t^2=(1+gv)^2$. Over odd
prime powers we can write $1+gv=\epsilon t$ with
$\epsilon\in\{1,-1\}$. The system becomes
\begin{equation}\label{eq:ppsign}
  1+gv=\epsilon(1+hu),\qquad
  ky^2=a(u+v),\qquad ly^2=-at^3(u+\epsilon v).
\end{equation}
Over $2^j$ the signed equality holds at least modulo $2^{j-1}$,
by factoring the difference of the squares of two odd
numbers. For upper bounds one can work one level lower at a
cost bounded by $2^4$.

When $h,g$ are units put
\[
  C_\epsilon=a/h+\epsilon a/g,\qquad D=a/h+a/g .
\]
Then $w=h/(t-1)$, $b=g/(\epsilon t-1)$ and
\begin{equation}\label{eq:ppsystem}
  ky^2=C_\epsilon t-D,\qquad
  ly^2=t^3(C_\epsilon-Dt).
\end{equation}
The quantities $y,t,t-1,\epsilon t-1$ must be units. In
particular, over a field with $klD\ne0$, writing
$U=k/l$ and $c=(g-h)/(g+h)$ gives
\begin{equation}\label{eq:twoeqns}
 \begin{array}{c|c|c}
 \epsilon &\text{equation in }t& ly^2\\ \hline
 +1& Ut^3=-1 & D t^3(1-t)\\
 -1& Ut^4-Uc t^3+c t-1=0 & D t^3(c-t).
 \end{array}
\end{equation}
The value of $f$ at an exact critical point is $2y(k+l/t^2)$.
For \eqref{eq:evensum} the lift need only be critical modulo
$p^j$, so we always evaluate the full phase \eqref{eq:ppf}
at such a lift.

\subsect{A third diagonal at prime squares}
At $p^2$, even an accurate count modulo $p$ can overestimate
the contribution of the diagonals. Suppose $h=g=0$ modulo
$p$. In the terms with $k+l=0$ modulo $p$ there may be
nearly $p^2$ critical points. Whether the phases agree depends
on the upper digits of the four frequencies.

\begin{lem}\label{lem:third}
For cube-free $q$, uniformly for every subproduct of
\eqref{eq:crt}, we have
\begin{equation}\label{eq:third}
   |T_{\rm sub}(\bfx)|\ll q^{o(1)}
       \sum_{\substack{d_1d_2\mid q,\ d_1\mid h,\ d_2\mid k\\
                     d_1d_2\mid h+g,\ d_1d_2\mid k+l}} d_1d_2 .
\end{equation}
At $p^2$ with $p>3$, if $hg(h-g)(h+g)l\ne0\bmod p$,
there are at most fourteen critical points modulo $p$,
also over an algebraic closure.
\end{lem}
\begin{proof}
It suffices by Lemma~\ref{lem:local} to consider $q=p^2$,
$p>15$, for \eqref{eq:third}. The stationary calculations
will work for $p>3$. First use \eqref{eq:evensum}.
For $hg\ne0$ and $(k,l)\ne(0,0)$ in the residue field, the
polynomial
\[
           kt^3(C_\epsilon-Dt)-l(C_\epsilon t-D)
\]
is nonzero unless $C_\epsilon=D=0$, in which case there are
no solutions. In the positive branch remove $t-1$.
Thus there are at most seven choices for the signed root and
two for $y$. For $k=l=0$, \eqref{eq:ppsystem} and the
exclusions on $t$ require $g=-h$ and the positive sign.
If just one of $h,g$ vanishes, say $g=0$, then
$y=z$, $u=-2/h$ and $(k+l)y^2=2au$, leaving at most
two points. Finally $h=g=0$ forces $y=z,\ k+l=0$.
This leaves the following two cases.

If $p\mid h,g,k+l$, put $h=ps$, $g=pt$, $k+l=pr$.
Use lifts with $z=y$. In the next formula replace $1/w$
by $u/a$ and $1/b$ by $(ky^2-u)/a$ modulo $p$.
The sum is exactly
\begin{equation}\label{eq:upper}
  \sum_{y\ne0}\ \sum_{u\ne0,ky^2}
       e_p\left(ry+\frac{su^2+t(ky^2-u)^2}{ay}\right).
\end{equation}
Completing in $u$ costs $O(p)$ for the missing terms. If
$s+t\ne0$ in the field, completion of the square gives a
constant of modulus $\sqrt p$ times
\[
   \sum_{y\ne0}\chi_2(y)e_p\left(ry+\frac{st k^2}{a(s+t)}y^3\right),
\]
with $\chi_2$ quadratic. This is $O(\sqrt p)$ by the Weil
bound when the polynomial is nonconstant, and zero otherwise.
For $s+t=0$ the phase is linear in $u$ with slope $-2tky/a$.
Unless $tk=0$, the completed sum vanishes. Otherwise the
remaining phase is $ry$. The only cases costing more than
$O(p)$ have $r=0$ and either $s=t=0$ or $s+t=k=0$ in the
field. They give $(d_1,d_2)=(p^2,1)$ and $(p,p)$ respectively.
The latter term is necessary. For $h=k=p,\ g=l=-p$ the value
of \eqref{eq:upper} is $(p-1)^2$.

If $p\nmid h$ and $p\mid h+g,k,l$, put $h+g=pd$, $k=pr$,
$l=ps$. Use lifts with $b=-w$. With $t=(w+h)/w$ and
$z=y/t^2$ modulo $p$ the sum is
\[
      \sum_{t\ne0,1}\sum_{y\ne0}
               e_p\left((r+s/t^2)y+c(t-1)^2/y\right),\qquad
               c=ad/h^2.
\]
At $c=0$ sum in $y$, giving $O(p)$ unless $r=s=0$, the
case $(1,p^2)$. For $c\ne0$ and $r=s=0$ the inner sum is
$-1$. Otherwise with $c\ne0$ the result is
\[
           \sqrt p\sum_{t\ne0,1}K_p\big(c(t-1)^2(r+s/t^2)\big).
\]
The rational map in the argument is nonconstant of degree
at most four. On a suitable open it is a finite \'etale cover
of an open of the torus. Thus the geometric monodromy of the
pullback is still $\SL_2$, since the original group is connected
and the image of the fundamental group has finite index.
The conductor is bounded by the degree and the local data
of Section~\ref{sec:local}. The trace formula and Deligne's
bound give $O(\sqrt p)$ for the sum of the normalized
Kloosterman sums, including the bounded number of omitted
points when they occur in the sum. This proves \eqref{eq:third}.
\end{proof}

\subsect{Counting at arbitrary depth}
For equal lengths the following weaker bound will suffice.
It treats the two signs in \eqref{eq:ppsign} separately.
Here the dependence of the exceptional classes on the first
three frequencies matters.

\begin{lem}\label{lem:depth}
Let $\nu\ge2$ and $r=\lceil\nu/2\rceil$. For fixed $h,g,k$
there are sets $\mathcal C_i$ of a bounded number of residues
modulo $p^i$ such that
\begin{align}
 |T_{p^\nu}(h,g,k,l)| \ll{}&
  \sum_{\substack{\alpha+\beta=s\le r\\p^\alpha\mid h,\ p^\beta\mid k\\
                     p^s\mid h+g,\ p^s\mid k+l}}
                      \min(p^\nu,p^{2s}) \notag\\
   &+\sum_{1\le i\le r}p^{i/2}\ind_{l\bmod p^i\in\mathcal C_i}.
                                                      \label{eq:depth}
\end{align}
All constants are absolute. The exponents in the first sum
are nonnegative.
\end{lem}
\begin{proof}
By Lemma~\ref{lem:ppcrit} it suffices to count the solutions of
\eqref{eq:ppsign} modulo $p^r$. At two we may reduce $r$ by
one for odd $\nu$ and by one for the sign choice, with an
absolute constant, taking a trivial bound if no digits are
left. In the proof $r$ denotes this reduced precision at two.
The cap $p^\nu$ in the first sum can be applied at the end,
using the trace bound following \eqref{eq:crt}.

For the positive sign, let $A_0,B_0$ be the valuations of
$h,k$ truncated at $r$. The valuation of $g$ truncated at $r$
is $A_0$ since $hu=gv$. We have
\[
          (h+g)u=gky^2/a,\qquad l=-kt^3 .
\]
Thus $p^s\mid h+g,k+l$ with $s=\min(r,A_0+B_0)$. If $s=r$
choose $u,y$ arbitrarily and then $v$ is determined. Split $s$
as $\alpha+\beta$ with $\alpha\le A_0,\ \beta\le B_0$.
If $s<r$, there are a bounded number of possibilities for $t$
modulo $p^{r-B_0}$ by the bound on cube roots of a unit.
Thus $u$ is fixed to a bounded number of classes modulo
$p^{r-s}$. The first equation fixes $y^2$ modulo $p^{r-s}$
in each case, again allowing a bounded number of unit roots.
This gives $O(p^{2s})$ solutions.

Take the negative sign and first let $p>3$. If $g=0$ modulo
$p$, then $h$ must be a unit and we have the triangular
system $u=-2/h$, $(k+l)y^2=2au$, $av=ky^2-au$ in the field.
Its Jacobian is invertible at every solution, so there are at
most two lifts. Interchanging $h,g$ treats the other case.
If both are units, write $C=C_{-1}$. The quantities
$Ct-D,C-Dt$ cannot vanish together modulo $p$, since
$D^2-C^2=4a^2/(hg)$. One of $k,l$ is a unit and determines
$y$ up to two choices for each $t$. We are left with the map
\begin{equation}\label{eq:criticalmap}
             \frac{k}{l}=\frac{Ct-D}{t^3(C-Dt)}
\end{equation}
in the chart with unit denominator, inverting if needed.
When $CD=0$ modulo $p$, the right side reduces to a power of
exponent $-2$ or $-4$. Otherwise its derivative has numerator,
up to units where $t(C-Dt)$ is invertible,
\[
                     3CDt^2-(2C^2+4D^2)t+3CD.
\]
A repeated root would be $1$ or $-1$ by the product of the
roots. Both are excluded. Admissible zeros and poles of the
map are simple. Hence all the ramification points to consider
are simple, with $kl$ a unit.

Write $l/k=R(t)$ near such a point. Lift it to a zero $\tau$
of $R'$ in $\Zp$ by Hensel's lemma. On its residue disc,
\[
         R(t)-R(\tau)=(t-\tau)^2 U(t),\qquad U(\tau)\in\Zp^* .
\]
The change of variable $(t-\tau)\sqrt{U(t)/U(\tau)}$, with
square root congruent to one, is an isometry by its power
series. Counting square roots gives $O(p^{i/2})$ solutions in
the disc for $i=\min(r,\vp(l-kR(\tau)))$. Thus the classes
$kR(\tau)$ give the required sets. Unramified solutions cost
$O(1)$ by the degree and Hensel's lemma.

\subsect{The two small characteristics}
Here are details making the constants uniform in the depth at
$p=2,3$. Work on the compact set of parameters $a,h,g,k,l$
in $\Zp$, with $a$ a unit, and unit variables $u,v,y$ with
$t,1+gv$ units. Near an exact solution of the negative system
whose Jacobian in $u,v,y$ is invertible over $\Qp$, there are
$O(1)$ solutions modulo $p^r$ for fixed parameters. Indeed, if
the determinant has valuation at most $c$ in a neighbourhood,
two such solutions in the same ball of radius $p^{-c-1}$ are
congruent modulo $p^{r-c}$, by Taylor expansion and the adjugate.
Both the number of balls and the cost of the last digits are bounded.

At an exact singular solution in characteristic zero, $h,g$
are nonzero by the triangular calculation. One can thus use
$t$ in place of $u$ and determine $v$ at a bounded loss of
precision in a small neighbourhood. Over $\Qp$ we have
$t\ne0,1,-1$. An equation in $y^2$ has nonzero derivative
in $y$. By the calculation with \eqref{eq:criticalmap},
singularity requires $kl\ne0$ and a simple zero of $R'$.
By the implicit function theorem over $\Qp$ the zero $\tau$
varies analytically with $h,g$ in a small product of balls.
Take the balls compact and small enough that the divisors
in the rational functions stay nonzero. Then $U(\tau)$ is
nonzero with valuation bounded in absolute value. Shrinking
the balls further puts $U(t)/U(\tau)$ in
$1+p^3\Zp$ and makes the same square root substitution an
isometry, also at two by the binomial series and the unit
derivative at the centre.

More explicitly, with a fixed loss of $c$ digits on this
neighbourhood, any solution at precision $r$ satisfies
$l-kR(t)=0\bmod p^{r-c}$. For each $t$ at this precision
there are a bounded number of choices of $u,v,y$ modulo
$p^r$, from the two linear substitutions and the equation with
nonzero derivative in $y$. All these losses are bounded since
the divisors are nonzero at the centre. The square root count
again gives $O(p^{\min(r,\vp(l-kR(\tau)))/2})$ choices for
$t$ with a constant depending on the neighbourhood. We can
ensure $kR(\tau)$ is integral by continuity from its value at
the centre. For the upper bound we use the classes from every
such chart in which $a,h,g,k$ are defined, irrespective of $l$.

Finitely many neighbourhoods cover the compact set of exact
solutions. In the compact complement, the possible precision
of approximate solutions is bounded, since otherwise a limit
would be an exact solution. The constants are absolute since
there are just two primes in this argument.
\end{proof}

\subsect{An absolute moment in the original box}
Put $H=\lfloor q^\theta/5\rfloor$ with $1/3<\theta\le1/2$.
Use $\avg$ for sums over $|h|,|g|,|k|,|l|\le2H$ divided by
$H^4$. Define
\begin{equation}\label{eq:Z}
 Z(\bfx)=\prod_{p^\nu\ppdiv q}\max(1,|T_{p^\nu}(\bfx)|)
\end{equation}
with the parameters in \eqref{eq:crt}.

\begin{lem}\label{lem:Z}
For $0<\eta<\theta-1/3$, we have $\avg Z^{1+\eta}\ll q^{o(1)}$.
For any fixed nonzero integral polynomial $\Delta$ in the four
frequencies, of degree $D\ge1$, and any $Q\mid q$, the
proportion of the box with $(Q,\Delta(\bfx))>q^\epsilon$ is
\begin{equation}\label{eq:largegcd}
                  \ll_\Delta q^{o(1)}(q^{-\epsilon/D}+H^{-1}).
\end{equation}
\end{lem}
\begin{proof}
Expand the bounds of Lemmas~\ref{lem:local} and~\ref{lem:depth}
with a constant term allowed at every prime. There are
$q^{o(1)}$ choices by the divisor bound. For one term, put
the first sum of \eqref{eq:depth} and the two prime diagonals
in one group, and its second sum in another. Let $q_+,q_-$
be the respective products of the full prime powers.
The first group has weight at most $\min(q_+,f^2)$, with
\[
  f_1 f_2=f\mid q_+,\qquad
        f_1\mid h,\qquad f_2\mid k,\qquad f\mid h+g,k+l .
\]
The second has weight $\sqrt d$ for $d\mid q_-$ with
$d\le q_-^{2/3}$, since $\lceil\nu/2\rceil\le 2\nu/3$ for
$\nu\ge2$. For fixed $h,g,k$ it leaves at most $q^{o(1)}$
choices of $l$ modulo $d$. As $(f,d)=1$, choosing $h,k,g,l$
in this order gives the proportion
\[
 \ll q^{o(1)}(1/f_1+1/H)(1/f_2+1/H)(1/f+1/H)(1/(fd)+1/H).
\]
For $f\le H$ the first moment of the term is thus
$\ll q^{o(1)}(1/(f\sqrt d)+\sqrt d/H)$. Raising the exponent
to $1+\eta$ costs at most $(f^2\sqrt d)^\eta$ on the first
summand and $q^\eta$ on the second. Both estimates suffice.
For $f>H$ the proportion is $O(q^{o(1)}H^{-3})$ and the weight
at most $q$. The triangle inequality in $L^{1+\eta}$ finishes
the first assertion.

For the second, take a primitive integral direction on which
the top homogeneous part of $\Delta$ is nonzero and complete
to a unimodular basis. In a containing box in these coordinates,
fix the three other variables. The last variable has a polynomial
of degree $D$ with fixed nonzero leading coefficient $c$.
For a divisor $d\mid Q$, each $p^i\ppdiv d$ requires, if
$d\mid\Delta$, proximity within $p^{-(i-\vp(c))/D}$ of one
of the $D$ roots in $\overline{\Qp}$, by factorisation.
Each ball permits at most one class of integers modulo
$p^{\max(0,\lceil(i-\vp(c))/D\rceil)}$. Combining gives
$q^{o(1)}$ classes of a modulus at least $(d/|c|)^{1/D}$.
The box has sides $O_\Delta(H)$, so summing over divisors
$d>q^\epsilon$ proves \eqref{eq:largegcd}.
\end{proof}

\section{Three translation parameters at a prime square}\label{sec:square}

We now exploit the variation of the phases in \eqref{eq:evensum}.
For $q=p^2$ the upper digits of the translating parameters
enter linearly. Summing them imposes three equations. We
will count the dimension of their common zero set even when
the shifts are restricted by an additive relation. The key
is that the two equations in \eqref{eq:twoeqns} give
independent systems of algebraic functions.

\subsect{Two sections}
Take one of the following affine parametrisations $\pi$
of a section of the four frequencies, over $\Z/p^\nu\Z$
or over a field. We use both $\nu=2$ and $\nu=1$.
\begin{equation}\label{eq:sections}
\begin{array}{c|c|c}
 &\bfx&\pi(\bfx)\\ \hline
 \mathrm{I}&(h,g,k)&(h,g,k,1)\\
 \mathrm{II}&(r,k,l)&(h_0+\beta r,g_0-\alpha r,k,l).
\end{array}
\end{equation}
In II we assume $\alpha h_0+\beta g_0$ is a unit. Thus
$\alpha h+\beta g$ stays fixed at this unit and $\pi$ is
injective. Put
\begin{equation}\label{eq:localL}
       L_{p^\nu}(\bfx)
        = \ind_{p\nmid hg(h-g)(h+g)l}T_{p^\nu}(\pi(\bfx)).
\end{equation}
We use the same definition with the nonvanishing test over
extensions of the residue field when $\nu=1$.

For a solution of \eqref{eq:ppsystem} let $\bfu$ be the
gradient in the three free parameters of the phase
$f_{\pi(\bfx)}$, evaluated at the critical point. In I and
II, respectively, it is
\begin{align}
  &\left(\frac{a(t-1)^2}{h^2y},
              \frac{a(\epsilon t-1)^2}{g^2y},y\right),
                                                        \label{eq:gradi}\\
  &\left(\frac ay\left(\frac{\beta(t-1)^2}{h^2}
                   -\frac{\alpha(\epsilon t-1)^2}{g^2}\right),
                     y,\frac y{t^2}\right).            \label{eq:gradii}
\end{align}
Indeed $\partial_h f=a/(z(w+h)^2)$, with the analogous
formula in $g$, and $\partial_k f=y$, $\partial_l f=z$.

Fix $n\ge1$ and $\tau=0$ or $1$, and put $b=6n+6\tau$,
$s_i=1$ for $i\le b/2$, $s_i=-1$ otherwise. Let $E$ be the
space of $b$ triplets $\bfv_i$, subject when $\tau=1$ to
the three equations
\begin{equation}\label{eq:threeplane}
                        \sum_i s_i\bfv_i=0.
\end{equation}
Its dimension is $e=3b-3\tau$.

\begin{prop}\label{prop:square}
For $p$ sufficiently large in terms of $n$, there are nested
closed sets $Z_0=E\supseteq Z_1\supseteq Z_2\supseteq Z_3$
over the residue field, of bounded degree in terms of $n$,
such that $\codim_E Z_i\ge ni$. With $Z_4=\varnothing$,
\begin{equation}\label{eq:stratasq}
  \abs{\sum_{\bfx\bmod p^2}
       \prod_{j=1}^b L_{p^2}(\bfx+\bfv_j)}
       \ll_n p^{3+i}\qquad
       ((\overline{\bfv}_j)_j\in Z_i\setminus Z_{i+1}).
\end{equation}
Only reduction modulo $p$ of the shifts is used to specify
the stratum. The lifts in the sum are arbitrary.
\end{prop}

To start the proof, expand by \eqref{eq:evensum}, conjugating
the factors with $s_j=-1$ by reality. Adding $p\bfw$ to
$\bfx$ preserves the stationary points modulo $p$ and
multiplies each term of the product by
$e_p(\bfw\cdot\sum_j s_j\bfu_j)$, where $\bfu_j$ is computed
at the corresponding point over $\bfx+\bfv_j$ in the field.
Orthogonality gives a bound of $p^3$ times the number of
solutions over $\F_p$ of
\begin{equation}\label{eq:sumgrad}
                          \sum_j s_j\bfu_j=0
\end{equation}
in the three parameters $\bfx$ and the $b$ choices of
critical points, with the restrictions of \eqref{eq:localL}.
The choices over each $\bfx$ are finite by Lemma~\ref{lem:third}.
We will show that shifts for which this solution space has
geometric dimension at least $i$ cost at least $ni$
dimensions in $E$. We first establish the independence used
in this dimension count.

\subsect{Permutations of the critical points}
Work over $F=\overline{\F}_p$ and first regard $\bfx$ as
a triple of indeterminates. In either section, $c=(g-h)/(g+h)$
is nonconstant. With $U=k/l$ and $D=a/h+a/g$, the equations
for $t$ in \eqref{eq:twoeqns}, after cancellation of the
forbidden factor $t-1$ on the positive branch, come from
\begin{equation}\label{eq:maps}
       U=-t^{-3},\qquad U=\frac{ct-1}{t^3(c-t)} .
\end{equation}
Over the field of the parameters other than $k$, $U$ is
indeterminate. The maps are of degrees three and four
without cancellation, so the equations are irreducible
over $F(\bfx)$ and separable for $p>5$. Irreducibility also
follows by viewing the cleared equation as linear in $U$,
with coprime coefficients in $t$, and applying Gauss's lemma.

For either branch, let $d=3$ or $4$ be the number of
roots $t_i$. Choose one $y_i$ above each root by
\eqref{eq:twoeqns}. The Galois group of the field of
all the solutions acts by signed permutations on $F^d$,
with the signs recording the choice of square root. It
contains every individual sign change.

For the cubic, at the generic point of $k+l=0$,
only the root reducing to $1$ gives a simple zero of the
radicand, and the other two give units. Inertia changes
one sign. Conjugate by transitivity.
For the quartic, at least one of $h,g$ varies. At its zero
the other is generically a unit. For $h=0$ or $g=0$ the
quartic reduces respectively to
\[
             (t-1)(Ut^3+1),\qquad (t+1)(Ut^3-1).
\]
The roots are distinct at the generic point. If $P(t)$ is
the quartic in \eqref{eq:twoeqns}, then $P(c)=c^2-1$ has
a simple zero. Thus $c-t$ has a simple zero on the single
branch reducing to $c$ and cancels the simple pole of $D$
in $y^2$. The other three radicands have simple poles.
These calculations can be made over the strict henselisation
of the local discrete valuation ring, so inertia changes
exactly three signs. The conjugates of this pattern generate
all sign changes since the matrix with zeros on the diagonal
and ones elsewhere is invertible over $\F_2$ in dimension four.

Each signed representation is faithful on the group of the
field of all the solutions of its branch. It is irreducible
since the individual sign changes force a stable subspace to
be spanned by coordinate vectors, and the permutation group
is transitive.

\subsect{Separating translates}
The ramification locus of each representation contains
three affine planes with independent normals. In I take
$h=0,g=0,k=0$. At the first two planes the cubic has simple
poles of all three radicands, and the quartic was just treated.
In II take a zero of a varying $h$ or $g$ together with
$k=0,l=0$. For both maps in \eqref{eq:maps} there is
ramification of index three over each of $U=0,\infty$.
On the other hand the ramification locus is contained in a
proper closed set of bounded degree. We can remove the
denominators, leading coefficients and discriminants of the
two equations in $t$ and the zeros and poles of the norms
of the radicands. On the resulting open the algebras of
roots and then of square roots are finite \'etale.

Now replace $\bfx$ by $\bfx+\bfw$ where $\bfx\in F^3$
is fixed and $\bfw$ is the triple of indeterminates.
For each fixed $\bfx$ there are only a bounded number of
$\bfx'$ for which a representation at $\bfx'+\bfw$ can be
isomorphic to one at $\bfx+\bfw$ as representations of the
absolute Galois group of $F(\bfw)$. Indeed the kernels
would agree. By faithfulness the ramification would be
the same. The three translated planes for $\bfx'$ would have
to be components of the closed set just constructed for
$\bfx$, and the three offsets determine $\bfx'$.
Call a list separated if these containments of triples of
planes are excluded for each later entry relative to each
earlier one, for either branch. This is a constructible
condition of bounded complexity, by testing polynomial
identities on the planes.

\begin{lem}\label{lem:diff}
For a separated list $\bfx_1,\ldots,\bfx_n$, choose
over each $\bfx_i+\bfw$ either branch and any critical point
in a common algebraic closure of $F(\bfw)$. The $3n$
components of the resulting $\bfu_i$, together with
$1,w_1,w_2,w_3$, are linearly independent over $F$.
Their differentials, omitting the constant, are also linearly
independent over $F$ for $p$ sufficiently large in terms of $n$.
\end{lem}
\begin{proof}
First consider one triple $\bfu$. In I multiply an alleged
linear relation by $y$ and replace $y^2$ by
$(C_\epsilon t-D)/k$. This gives a polynomial in $t$ of degree
at most two. It vanishes identically since the minimal
degree over $F(\bfx)$ is three or four. The
quadratic coefficient requires $\lambda_1/h^2+\lambda_2/g^2=0$.
This forces $\lambda_1=\lambda_2=0$ and hence $\lambda_3=0$.

In II multiply again by $y$, replacing $y^2$ as before and
$y^2/t^2$ by $t(C_\epsilon-Dt)/l$. The resulting polynomial
again has degree at most two. Its constant coefficient requires
\[
        \lambda_1 a\left(\beta/h^2-\alpha/g^2\right)
                                -\lambda_2 D/k=0.
\]
The term in parentheses is nonzero as a rational function,
since the nonconstant linear factors have distinct zeros and
at least one varies. Independence of $k$ now gives the claim.

The conjugates of any nonzero constant combination of the
three components span a copy of the signed representation.
Indeed mapping each basis vector to the same combination
evaluated at $t_i,y_i$ is equivariant, since changing the
sign of $y_i$ changes the sign of the value. The map is
injective by irreducibility. For different entries these
simple nontrivial representations are pairwise nonisomorphic
by separation. Their sum is direct and has zero intersection
with the invariants. This excludes every relation, even
after adding any rational function of $\bfw$.

For the differential assertion take a nonconstant combination
$f_0$ of the indicated functions. Its monic minimal polynomial
over $F(\bfw)$ has coefficients of bounded rational degree
in terms of $n$. To see this, take the tensor product of the
chosen branch algebras from \eqref{eq:twoeqns}, each in the basis
$t^i y^j$ with $0\le i<d$, $j=0,1$. Multiplication matrices
and the inverses of the required units have bounded size and
degree, by the adjugate formula. The characteristic polynomial
of multiplication by $f_0$ gives, after clearing denominators,
an equation of bounded total degree. Gauss's lemma gives the
same bound for the primitive irreducible factor and hence
the claimed bound for the monic coefficients.

If $\dd f_0=0$, differentiate the minimal equation with respect
to each $w_i$. The derivations extend to the separable fields
in question. The resulting equations have smaller degree,
so all derivatives of the coefficients vanish. They belong
to $F(w_1^p,w_2^p,w_3^p)$ and hence are constant by the
degree bound if $p$ is sufficiently large. This contradicts
$f_0\notin F$.
\end{proof}

\subsect{Incidence with positive-dimensional fibres}
\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:square}]
For each tuple of shifts in $E$, let $Y$ be the projection
onto $\bfx$ of the solutions of \eqref{eq:sumgrad}, keeping all
open conditions. The projection has finite fibres. If
$\dim Y\ge i>0$, then separated lists of $n$ entries from $Y$
have dimension at least $ni$. Indeed take the entries successively
in a dense open in a component of the closure of dimension
at least $i$. Each earlier entry forbids only finitely many
additional choices.

Fix a separated list. For a single shift $\bfw$, take one
critical point simultaneously over each $\bfx_i+\bfw$.
These choices form a space with finite fibres over $\bfw$.
Over a dense open it is finite \'etale, taking a disjoint
union over the choices of branches. We may remove also
the resultants with the forbidden values of $t$. Points
over the complement have dimension at most two. On this
space consider
\[
 \Phi=(\bfu_1,\ldots,\bfu_n)\quad\text{or}\quad
        (\bfu_1,\ldots,\bfu_n,\bfw)
 \quad\text{according as }\tau=0\text{ or }1,\qquad
 D=3n+3\tau.
\]
For each nonzero linear form $\lambda$ on $F^D$, the locus
where $\dd(\lambda\Phi)$ vanishes in the \'etale open has
dimension at most two. Indeed the differential is nonzero
at the generic point of every component by Lemma~\ref{lem:diff}.

Take $b$ copies of this space. The equations for the list,
including \eqref{eq:threeplane} when required, are
$\sum_j s_j\Phi_j=0$. Split the factors according as they
lie in the \'etale open or its complement. If the differentials
from the open factors together have rank $D$, fix the factors
in the complement and apply the Jacobian criterion on the
remaining smooth product. The total dimension is at most
$3b-D$. Otherwise a projective linear form in a space of
dimension $D-1$ annihilates all those differentials. For a
fixed form each factor, on or off the open, has dimension
at most two. This gives
\[
                       2b+D-1\le 3b-D
\]
since $b=2D$. Adding the $3n$ parameters of the list gives
an incidence space of dimension at most $3b-D+3n=e$.
Its fibres over shifts with $\dim Y\ge i$ have dimension at
least $ni$, proving the codimension assertion.

For clarity about uniformity, the sets used here are
constructible in fixed families of finite presentation over
the integers with the section and $a$ as parameters. Images
and the loci of given geometric fibre dimension are
constructible by Chevalley's theorem and constructibility
of fibre dimension \cite[Tags 054K and 05F9]{Stacks}. A finite description by locally closed
sets on the base gives a uniform degree bound for their
closures in each fixed parameter fibre by B\'ezout. Take as
$Z_i$ the closures of the sets of shifts with $\dim Y\ge i$,
in the fibre of the given parameters. The degree bound
for the solution spaces of \eqref{eq:sumgrad} also gives
$O_n(p^i)$ points on a fibre of dimension at most $i$.
The factor $p^3$ from orthogonality proves \eqref{eq:stratasq}.
\end{proof}

\section{A common moment for primes and their squares}\label{sec:three}

The prime and square factors call for different ways of
proving cancellation. To combine them, we use three independent
translations in both cases. At a prime we still only need
the geometric group computed in one direction.

\begin{lem}\label{lem:primestrata}
In the notation of Proposition~\ref{prop:square}, for $p>15$
and $\nu=1$ the same assertion holds with the bound
$O_n(p^{(3+i)/2})$ and the sum over $\bfx\bmod p$.
\end{lem}
\begin{proof}
Over an extension of size $P$ write $L$ for the function
\eqref{eq:localL}. With $b,e,E$ as before, put
\[
  \Sigma(\bfv)=\sum_{\bfx}\prod_{i=1}^b L(\bfx+\bfv_i).
\]
We claim
\begin{equation}\label{eq:threeswap}
          \sum_{\bfv\in E}|\Sigma(\bfv)|^{2n}\ll_n P^{e+3n}.
\end{equation}
For a list $\mathcal X=(\bfx_1,\ldots,\bfx_{2n})$ put
\[
  R_{\mathcal X}(c)=
      \sum_{\bfw}\psi(c\cdot\bfw)\prod_{i=1}^{2n} L(\bfx_i+\bfw),
         \qquad c\in\F_P^3 .
\]
Fix the two shifts other than the one in $k$. If any entry is
irregular the inner sum over the shift in $k$ vanishes. Otherwise
Corollary~\ref{cor:partners} bounds it by $O_n(\sqrt P)$
unless every entry in the shifted list has a partner among the
others. For each fixed pair of shifts there are $O_n(P^{3n})$
such exceptional lists, by choosing one entry per connected
component of the graph of partnerships. The parametrisations
\eqref{eq:sections} are injective and translation preserves
the count.

Write $B_{\mathcal X}$ for the number of these exceptional pairs
of shifts for the list. We have
\[
 B_{\mathcal X}\le P^2,\qquad
 \sum_{\mathcal X}B_{\mathcal X}\ll_n P^{3n+2},\qquad
       \max_c |R_{\mathcal X}(c)|\ll_n P^{5/2}+P B_{\mathcal X}.
\]
For $\tau=0$ the left hand side of \eqref{eq:threeswap} is the
sum of $|R_{\mathcal X}(0)|^b$ over lists by reality. This
costs $O_n(P^{6n+5b/2}+P^{3n+3b})$, as required since $b=6n$.
For $\tau=1$ the contribution per list is
$P^{-3}\sum_c |R_{\mathcal X}(c)|^b$ by orthogonality.
Reserve two powers for Parseval, which gives
$P^{-3}\sum_c |R_{\mathcal X}(c)|^2\ll_n P^3$. For the other
powers apply the bounds just proved. The result is
\[
  \ll_n P^3\left(P^{6n+5(b-2)/2}
             +P^{b-2+2(b-3)+3n+2}\right)
   =P^{6n+5b/2-2}+P^{3n+3b-3}\ll P^{e+3n}.
\]
Here $b=6n+6$ for $\tau=1$. The first exponent requires
$b/2\ge 3n+1$. This proves \eqref{eq:threeswap} in every
extension.

Apply \cite[Theorem 2.4]{FKMS} as in Lemma~\ref{lem:complete},
now on $E$ after eliminating the last triplet if $\tau=1$.
The same exponential sum presentation works with the
nonvanishing conditions on each $\bfx+\bfv_i$ and the affine
substitutions \eqref{eq:sections}. In particular the
complexity is bounded solely in terms of $n$. At weight
$3+i$ the dimension bound is $e+3n-n(3+i)=e-ni$.
\end{proof}

\subsect{Three maxima}
Let $m$ be cube-free with all prime factors sufficiently
large in terms of $n$. Define $L_m$ on triples modulo $m$ by
the Chinese product of \eqref{eq:localL}. Both the section
and the invertible parameter $a$ may vary with the prime
power. For a unit $u\bmod m$ and $W\ge m^{1/(2n)}$ an integer,
put
\begin{equation}\label{eq:Rmax}
 R(\bfx)=W^{-3}\sup_{I,P}
        \abs{\sum_{\bfw\in I}L_m(\bfx+u\bfw)e(P(\bfw))}.
\end{equation}
Here $I$ runs through boxes of integer intervals in $[1,W]^3$.
We use three choices for $P$.

\begin{prop}\label{prop:three}
For fixed positive integers $n,D$ we have
\begin{equation}\label{eq:threemoment}
      \sum_{\bfx\bmod m} R(\bfx)^b
                     \ll_{n,D} (2mW)^{o(1)} m^{3/2} W^\sigma
\end{equation}
in the following cases.
\[
 \begin{array}{c|c|c}
  P & b & \sigma\\ \hline
 0 & 6n & 0\\
 \text{real linear forms} &6n+6 &0\\
 \text{real polynomials of degree at most }D &6n&
                    C_D=\displaystyle\sum_{j=1}^D j\binom{j+2}{2}.
 \end{array}
\]
In each case $R(\bfx)\ll m^{o(1)}$.
\end{prop}
\begin{proof}
Pointwise boundedness follows from \eqref{eq:localL} and
the local estimates. Use $\tau=1$ in the middle row and
$\tau=0$ in the other two. For the moment coefficients
$\Sigma_{p^\nu}$ in the last two local results, we have
\begin{equation}\label{eq:threeabs}
 \sum_{\bfv\in E(\Z)\cap[1,W]^{3b}}
     \prod_{p^\nu\ppdiv m} |\Sigma_{p^\nu}(u\bfv)|
             \ll m^{3/2+o(1)} W^{3b-3\tau}.
\end{equation}
Indeed, dilating all shifts by $u$ preserves $E$ and the
pulled back strata have unchanged codimensions. Eliminate
the three dependent coordinates if necessary. At $p^\nu$
we must pay an extra $O_n(p^{\nu i/2})$ on a set of
codimension at least $ni$ modulo $p$.
In the proof of Lemma~\ref{lem:box}, if one coordinate
has boundedly many conditional possibilities at the primes
in $\mathcal P$, its saving up to $m^{o(1)}$ is
\[
     \min\left(W,\prod_{p\in\mathcal P}p\right)
           \ \ge\ \left(\prod_{\substack{p^\nu\ppdiv m\\
                                    p\in\mathcal P}}p^\nu\right)^{1/(2n)}
\]
since $\nu\le2$. Each prime occurs at least $ni$ times.
This proves \eqref{eq:threeabs}.

For linear phases use the product of three Dirichlet kernels
to pass to the full cube and take the maximum as in
Proposition~\ref{prop:moment}. The $b/2$-th power has
$O_n(W^3)$ frequencies. Its squared supremum is at most this
factor times its squared integral norm. The integral imposes
exactly \eqref{eq:threeplane} over the integers and
\eqref{eq:threeabs} supplies the compensating $W^{-3}$.

For $P=0$, a dyadic decomposition in each variable reduces
the maximum to sums of moments over disjoint boxes at each
triple of scales, as in Section~\ref{sec:boxes}.
For polynomial phases use the same boxes and also view the
sum as a trigonometric polynomial in the nonconstant
coefficients of $P$. Its $b/2$-th power has at most
$O_{n,D}(W^{C_D})$ frequencies, since each monomial of degree
$j$ gives a frequency of size $O_n(W^j)$. Cauchy and Parseval
give this loss on passing to the integral. The resulting
equalities on the shifts can all be dropped when majorising
by the absolute moment coefficients in \eqref{eq:threeabs}.
\end{proof}

\section{Two majorants of the same interval}\label{sec:unequal}

We first prove the $5/8$ bound for cube-free moduli, with
quantitative estimates for unequal intervals. This proof
also explains the role of homogeneity. We will shorten just
one of the four frequency ranges, then use that frequency as
a step.

Let $G_q(I,J)$ be the operator norm of the restriction of
$\AAa$ in \eqref{eq:unitary}. Its dependence on the unit
$a$ is implicit. We use throughout
\begin{equation}\label{eq:HK}
 \begin{gathered}
   |I|\le 2q^{1-s}+1,\qquad |J|\le 2q^{1-t}+1,\qquad
   s,t>0,\quad s+t\le1,\qquad \Lambda=s+t+\min(s,t)>1,\\
   H=\lfloor q^s/5\rfloor,\quad K=\lfloor q^t/5\rfloor,\qquad
   F=\min(H,K),\quad F_1=\max(H,K).
 \end{gathered}
\end{equation}

\begin{thm}\label{th:unequal}
For cube-free $q$ and \eqref{eq:HK}, suppose $s+t>3/4$.
Then $G_q(I,J)\ll q^{-c}$ for some $c>0$ with fixed margins.
More precisely let $n\ge1$ be an integer and $\gamma>0$.
Put $b=6n+6$, or $b=6n$ if both intervals lie within
$q^{1-s},q^{1-t}$ of zero, respectively. With
$z=1/(2n)+\gamma$, set
\begin{equation}\label{eq:uneqexp}
 \Delta_0=\min\left(\Lambda-1-z,\
       \tfrac23\min(\gamma/2,\min(s,t)-z),\
                   (2s+2t-z-3/2)/b\right).
\end{equation}
If $\Delta_0>0$, then
$G_q(I,J)\ll q^{-\Delta_0/4+o(1)}$.
\end{thm}

For instance $s=0.46$, $t=0.30$ gives $s+t=0.76$ and
$\Lambda=1.06$. Here $2s+3t=1.82$, outside the range
of Theorem~\ref{th:region} at $d=1$.

\subsect{Shortening one support}
Let $W=\lceil q^{1/(2n)}\rceil$ and
$F'=\lfloor F/(Wq^\gamma)\rfloor$. If $K\le H$, use the
weights of Section~\ref{sec:method} but with two different
majorants $V,V'$ of $J$, of indices $K,F'$ with the same
centre. Write $W_H$ also for the centred diagonal weight on
the first interval. With $S=\AAa^*W_H\AAa$ and $P_J$ the
projection on $J$, we have
\[
 G_q(I,J)^4\ll\|P_J S P_J\|_\op^2
       \ll \|V^{1/2}S(V')^{1/2}\|_{\rm HS}^2
       =\tr(SVSV').
\]
Here the second inequality uses the bounded inverse square
roots on $J$ and then the Hilbert--Schmidt norm. Both
majorants are bounded below there since $F'\le K$.
Thus we may use the sum in \eqref{eq:fourth} with the
weight of $l$ replaced by $w_{F'}$. If $H<K$ apply the
same inequality to the adjoint, rotating the trace to
shorten the range of $h$. Either way write $\xi$ for the
short frequency and
\[
                S_0=H^2K^2 F'/F\asymp q^{2s+2t-z}
\]
for the normalising volume.

\begin{lem}\label{lem:smalllarge}
On the box of doubled radii, with the sum divided by $S_0$
denoted by $\avg$, the product $Z$ of \eqref{eq:Z} satisfies
\begin{equation}\label{eq:smalllarge}
        Z\le Z_1+Z_2,\qquad
           \avg Z_1^3\ll q^{o(1)},\qquad
           \avg Z_2\ll q^{1-\Lambda+z+o(1)}
\end{equation}
for nonnegative $Z_i$. This also holds with $F'=F$ and $z=0$.
\end{lem}
\begin{proof}
Use Lemma~\ref{lem:third} for the largest subproduct.
For $f=d_1d_2\le F'$ the proportion satisfying the
divisibilities is $O(f^{-3})$. Choose one member of each
pair $(h,g),(k,l)$ first, imposing divisibility by $d_1,d_2$
respectively. The other members are then prescribed modulo
$f$. This does not require coprimality of $d_1,d_2$.
These terms give $Z_1$ by the triangle inequality in $L^3$.

For $F'<f\le F$, make the first choices from frequencies
of unchanged radius. Including the weight $f$, the first
moment is $O(1/(fF'))=O(1/(F')^2)$ per pair of divisors.
This suffices since $\Lambda-1\le\min(s,t)$ and
$z<\min(s,t)$. Above $F$ return to the box with unchanged
radii at a cost $O(q^z)$. The proportion for the first two
conditions is
$O((1/d_1+1/H)(1/d_2+1/K))=O(1/F)$. The other two give
$O(1/(F\min(f,F_1)))$ together. Including $f$ gives
$O(q^z/F^2)$ per pair if $f\le F_1$ and
$O(q^{1+z}/(F^2 F_1))$ otherwise. Summing proves the claim.
\end{proof}

\subsect{Dividing by the step}
\begin{proof}[Proof of Theorem~\ref{th:unequal}]
Let $B$ be the product of those full prime powers
$p^\nu\ppdiv q$ with $p$ too small for Proposition~\ref{prop:three}
or dividing $hg(h-g)(h+g)l$. For each fixed $B$ the
proportion of the box is
\begin{equation}\label{eq:badprop}
               \ll q^{o(1)}(\rad(B)^{-1}+1/F').
\end{equation}
In fact we may add any fixed number of primitive linear forms
to this test. Assign to each large prime a form which vanishes
and impose the resulting congruence on the last coordinate
with nonzero coefficient at that prime in a fixed ordering.
The product of the moduli is $\rad(B)$ up to a bounded
factor. Every boundary term in the coordinate counts has at
least one factor $1/F'$. This proves \eqref{eq:badprop}.
Since $\rad(B)\ge\sqrt B$, discard $B>q^\gamma$ by
\eqref{eq:smalllarge} and H\"older with exponent three on $Z_1$.

Fix a remaining $B$, and put $m=q/B$. For primes of $B$
keep the test defining $B$ in the sum. At primes of $m$
incorporate the regularity conditions into the function
\eqref{eq:localL}, which is zero off the regular set.
In particular $\xi$ must be a unit modulo $m$ and is
nonzero as an integer. In the full integer sum translate
the other three coordinates independently by $B\xi w_i$,
$1\le w_i\le W$, and average. Each displacement has size
at most $F$, and the conditions and factors at primes of $B$
are unchanged. At primes of $m$ divide all four frequencies
by $\xi$. We are on section I if $\xi=l$, or II with
$h=1$ if $\xi=h$. In the latter case choose the sign
of the displacement of $g$ to agree with the parametrisation.

Each triangular weight under translation has supremum and
total variation at most twice the reciprocal of its radius.
The centres give a linear phase in $\bfw$, zero for centred
intervals. Partial summation in the three coordinates bounds
the translated contribution up to a constant by
\begin{equation}\label{eq:Atrans}
              \frac1{S_0}\sum_{\bfv} Z(\bfv) R(\bfx(\bfv)).
\end{equation}
Here $\bfv$ denotes a frequency quadruple in the enlarged
box, $\bfx$ its three free parameters after normalisation
and $R$ is as in Proposition~\ref{prop:three} with unit $B$.
The bound $R\ll q^{o(1)}$ handles $Z_2$.

Two quadruples giving the same parameters satisfy
$\bfv\widetilde\xi=\widetilde{\bfv}\xi\bmod m$. These
equalities hold over $\Z$ since $4F_1 F'<m$ by $s+t\le1$,
$B\le q^\gamma$. For the resulting proportional pairs,
orient the ratio as $a'/d$ with $0<|a'|\le d$ in lowest
terms. Each coordinate of the first quadruple is divisible
by $d$, so $d\le 2F'$ since the short coordinate is nonzero.
There are $O(S_0/d^4)$ choices of the first quadruple and
$O(d)$ numerators. The multiplicities of $\bfx$ satisfy
$\sum_{\bfx}\nu(\bfx)^2\ll S_0$.

For later use, if a sum with normalisation $S_0$ is indexed
by objects $v$ carrying labels $x(v)$ of multiplicities
$\nu(x)$, suppose
\begin{equation}\label{eq:holderinput}
 S_0^{-1}\sum_v Z_1(v)^p\ll q^{o(1)},\qquad
             \sum_x(\nu(x)+\nu(x)^2)\ll S_0 q^{o(1)}
\end{equation}
for $p>1$. If $b\ge 2p/(p-1)$, then
\begin{equation}\label{eq:twoholder}
 S_0^{-1}\sum_v Z_1(v)R(x(v))\ll
            q^{o(1)}\left(S_0^{-1}\sum_x R(x)^b\right)^{1/b}.
\end{equation}
Indeed, use H\"older with $p,p'=p/(p-1)$, then apply it to
$\sum_x\nu(x)R(x)^{p'}$ with exponent $b/p'$ on the powers
of $R$. The exponent on $\nu$ lies in $[1,2]$.

With $p=3$, \eqref{eq:twoholder} and Proposition~\ref{prop:three}
give $q^{o(1)}(m^{3/2}/S_0)^{1/b}$ for the $Z_1$ term in
\eqref{eq:Atrans}. There are $q^{o(1)}$ choices of $B$.
Together with the discarded terms this gives \eqref{eq:uneqexp}
on the trace. Taking fourth roots proves the theorem.
\end{proof}

\begin{cor}\label{cor:radius}
For a cube-free modulus $q$ and intervals of radii $M,N$
centred at zero with $\sqrt q\le M,N\le q/3$, we have for any
fixed integer $n\ge8$
\begin{equation}\label{eq:radius}
    G_q(I,J)\ll_n q^{o(1)}
       \left(\frac{M^2 N^2}{q^{5/2-1/(2n)}}\right)^{1/(24n+12)} .
\end{equation}
\end{cor}
\begin{proof}
Use $G_q\le1$ if the parenthesis is at least one.
Otherwise put $M=q^{1-s},\ N=q^{1-t}$ and
$A_0=2s+2t-3/2-1/(2n)>0$. Set $b=6n$ and
$\gamma=3A_0/(6n+3)$. Since $s,t\le1/2$,
$\Lambda-1\ge 2s+2t-3/2$ and $\min(s,t)>1/4$.
Also $z\le1/n$ and $\gamma/2\le\min(s,t)-z$.
Thus \eqref{eq:uneqexp} gives
$\min(\gamma/3,(A_0-\gamma)/(6n))=A_0/(6n+3)$.
The estimates in the proof are uniform as $A_0$ decreases
to zero. The shortened radius stays above a fixed power of
$q$ and the divisor bound in \eqref{eq:badprop} still applies.
This yields \eqref{eq:radius}.
\end{proof}

\section{Steps from small linear combinations}\label{sec:lattice}

Suppose the step must be a multiple of $d$ and have size
at most $H/W$. Shortening a frequency to $H/(dW)$ can
make the cost of the diagonals too large. Instead we will
divide a linear combination of two frequencies by a prime
of suitable size. We need many choices on most pairs.
Two primes in the second moment can have product larger
than $H$, so the boundary error in counting congruences
separately would be too large.

\begin{lem}\label{lem:choices}
Let $H,C$ be positive integers, $4C^2\le R\le H$. Let
$\mathcal L$ be the set of forms
$L(h,g)=\alpha h+\beta g$, with $1\le\alpha,\beta\le C$,
$(\alpha,\beta)=1$. Use either all primes in $(R,2R]$ or
the subset excluding those dividing $q$, in the latter case
assuming $R$ exceeds a fixed positive power of $q$. Put
\[
  N(h,g)=\#\{(L,P): L\in\mathcal L,\ P\text{ in the list},
                        \ P\mid L(h,g)\ne0\},\qquad
  M_0=|\mathcal L|\sum_P1/P .
\]
Then $M_0\asymp C^2/\log(2R)$ for sufficiently large $R$,
$N\ll C^2\log(2CH)/\log(2R)$, and for uniform integers
$h,g$ in $[-H,H]$,
\begin{equation}\label{eq:N}
 \mathbb E\abs{N/M_0-1}^2\ll
                    \frac{\log(2R)}{C^2}+\frac{C R}H .
\end{equation}
\end{lem}
\begin{proof}
The first claim follows from the prime number theorem,
$|\mathcal L|\asymp C^2$ by coprimality, and the bound
$\log q/\log R$ for the number of excluded primes in the
second case. The bound on $N$ uses the product of primes
dividing a nonzero integer of size at most $2CH$. For
each $(L,P)$ the congruence has probability $1/P+O(1/H)$
by fixing $h$, and equality to zero has probability $O(1/H)$.
Hence $\mathbb E N=M_0(1+O(R/H))$.

For distinct $L,L'$ the two congruences at $P,P'$ define a
lattice of determinant $PP'$. For distinct primes use the
Chinese remainder theorem, and for the same prime use that
the determinant of the two forms is nonzero and of absolute
value at most $2C^2<P$. Any nonzero lattice vector has
length at least $R/(2C)$ since at least one of the forms
takes a nonzero value there.

A planar lattice of determinant $\Delta$ and shortest
length $\ell$ has $S^2/\Delta+O(1+S/\ell)$ points in a
half-open square of side $S$. To verify this, use the lines
parallel to a shortest vector with spacing $\Delta/\ell$.
The rounding error per line is $O(1)$ and there are
$O(1+S\ell/\Delta)$ lines, with $\ell^2\ll\Delta$ by
the pigeonhole principle in a fundamental domain. The
section lengths have total variation $O(S)$, so comparison
of their Riemann sum with the area adds $O(S/\ell)$.
With $S=2H+1$ and the faces moved by half a unit, we obtain
an upper bound for the joint probability of
\[
  \frac1{PP'}+O\left(\frac C{HR}+\frac1{H^2}\right)
                 =\frac{1+O(C R/H)}{PP'} .
\]

For the same form and distinct primes we must have
$L=jPP'$ with $0<|j|\le 2A H/(PP')$, $A=\max(\alpha,\beta)$.
For each $j$ the solutions lie on a line with spacing at
least $A$ by coprimality, giving $O(H/A)$ solutions.
This gives $O(1/(PP'))$ for the probability even if $PP'>H$.
These terms cost $O(M_0^2/C^2)$ in all and identical pairs
cost $\mathbb E N$. Combining the bounds gives \eqref{eq:N}.
\end{proof}

\subsect{An explicit bound with a divisor}
For squarefree moduli the translation in $k$ alone allows us
to keep the constants in the exponents small. The variant
with three translations will be used in Section~\ref{sec:mixed}.

\begin{thm}\label{th:shiftdiv}
Use \eqref{eq:HK} with $q$ squarefree and
$d\mid q$, $\rho=\log_q d<t\le1/2$. Fix an integer $n\ge1$
and $\gamma,\kappa>0$. Take $\tau=0$ if $J$ lies within
$q^{1-t}$ of zero, $\tau=1$ otherwise, and put
\[
 v=\frac{1-\rho}{2n},\qquad b=6n+2\tau,\qquad
 \xi=\min(2\kappa,s-3\kappa,t-\rho-\gamma-v-2\kappa).
\]
Set
\begin{align}
 A_1&=2s+2t-\tfrac32(1-\rho)-2\kappa,\notag\\
 A_2&=s+3t-\tfrac32+\rho/2-v-\kappa,\notag\\
 \Delta_1&=\min\left(\Lambda-1,\ \tfrac23\min(\gamma,s,t,\xi),\
                                    A_1/b,\ A_2/b\right).          \label{eq:expdiv}
\end{align}
For $\Delta_1>0$ we have $G_q(I,J)\ll q^{-\Delta_1/4+o(1)}$.
In particular for $s=t$ and $0\le \rho\le1/3$ we obtain
a power saving up to lengths $q^{5/8+\rho/8-\epsilon}$.
\end{thm}
\begin{proof}
Use \eqref{eq:fourth} and Lemma~\ref{lem:smalllarge} with
$z=0$. Let $B$ be the product of primes of $q/d$ at most
fifteen or dividing $hg(h-g)(h+g)l$. By \eqref{eq:badprop}
with $\rad B=B$ discard $B>q^\gamma$ at the indicated cost
using H\"older and \eqref{eq:smalllarge}. For each remaining $B$
put
\[
 C=\lceil q^\kappa\rceil,\quad W=\lceil(q/d)^{1/(2n)}\rceil,\quad
    D_0=dB,\qquad R=4C^2+4C D_0 W H/K .
\]
We have $R\le H$ for large $q$ since $\xi>0$. By
Lemma~\ref{lem:choices} with the full list of primes, pairs
with $N<M_0/2$ have proportion $\ll q^{-\xi+o(1)}$.
Use this estimate on the whole box separately for each $B$.
Discard these terms also by \eqref{eq:smalllarge}.
For other pairs, average over the $N$ choices. Each gives
\[
        u=D_0 L(h,g)/P\in\Z,\qquad 0<|u|\le K/W,\qquad
                        D=(u,q),\quad m=q/D .
\]
Here $D_0\mid D$, including when $P\mid q$. The choices do
not depend on $k$.

Translate $k$ by $uw$ for $1\le w\le W$ and average.
The factor $T_D$ stays fixed. At modulus $m$ divide all
four frequencies by $u$, a unit there since $q$ is squarefree.
The new parameters $(k',h',g',l')$ lie on the hyperplane
\[
                      D_0 L(h',g')=P\bmod m .
\]
At each prime of $m$ this is a genuine affine equation
since $D_0$ is invertible there and $L$ is primitive. Its
right hand side is allowed to vanish. The open conditions
hold by the choice of $B$.

Partial summation leaves the maximum of
Proposition~\ref{prop:moment}, divided by $W$, on the section
with $d_0=3$, $j=3n$. This maximum is $\ll q^{o(1)}$.
Since $N\gg C^2/\log(2R)$, take the normalisation
$S_0=C^2H^2K^2$ up to $q^{o(1)}$. There are at most
$C^2q^{o(1)}$ choices at each enlarged quadruple, so
\eqref{eq:smalllarge} still bounds the terms from $Z_2$
and the third moment of $Z_1$ with these choices.

For fixed $B,D,L,P$, equality of the four normalised
parameters gives $\bfv\widetilde u=\widetilde{\bfv}u\bmod q$,
since the steps are multiples of $D$ and $(D,m)=1$.
These are equalities in $\Z$ since $4\max(H,K)K/W<q$
by $s+t\le1,\ t\le1/2$. Also $hl\ne0$, since
$m\ge qW/K>1$ and the parameters are regular there. Counting
proportional pairs as in Section~\ref{sec:unequal} now gives
$O(H^2K^2)$ possibilities. Each pair carries at most
$C^2 q^{o(1)}$ choices of labels, by looking at the first
quadruple. Thus the multiplicities with labels including
$B,D,L,P$ satisfy \eqref{eq:holderinput}.

The sum of the $b$-th powers of the maxima without multiplicity
for fixed $B,D$ is at most $q^{o(1)} C^2 R m^{3/2}$ by
Proposition~\ref{prop:moment}, since $W\ge m^{1/(2n)}$.
After division by $S_0$ the main factor is bounded by
\[
 \frac{R m^{3/2}}{H^2 K^2}\ll
  \frac{q^{3/2}}{H^2K^2}\left(\frac{C^2}{d^{3/2}}
                         +\frac{CWH}{\sqrt d K}\right)
              \ll q^{-A_1}+q^{-A_2}.
\]
Sum over the divisor choices and use \eqref{eq:twoholder}
with $p=3$. This proves \eqref{eq:expdiv} on the fourth
moment. For the last assertion take
$s=t=(3-\rho)/8+\epsilon$ after decreasing $\epsilon$ if
needed, then take $n$ sufficiently large and $\gamma,\kappa$
sufficiently small.
\end{proof}

\section{Polynomial phases at high prime powers}\label{sec:lift}

For $\nu\ge3$ we can make the complete sum vary like a
bounded number of polynomial phases by restricting a
translation to a progression. For mixed moduli the aim is
to use Proposition~\ref{prop:three} on the other prime
powers, so the precise coefficients of the polynomials will
not matter. When nearly all of $q$ consists of high powers
we will need one further property. The leading coefficient
in a particular direction has large denominator and varies
in a controlled way under dilations.

For earlier uses of $p$-adic phases in Kloosterman sums,
see the Weyl differencing in Khan \cite[Section 2]{Khan},
the alternative between cancellation and close shifts in
Mili\'cevi\'c and Zhang \cite[Theorem 4]{MZ}, and the estimates
for complete sums of shifted products in Mili\'cevi\'c,
Robinson and Shupe \cite[Theorem 1.1 and Proposition 5.3]{MRS}.
Here the phase to be differentiated is a critical value of
\eqref{eq:ppf} on a branch of the cubic or quartic.

In this section $\bfx=(h,g,k,l)$ and $P=(w,b,y,z)$ denote
the frequencies and internal variables of \eqref{eq:ppf}.
Keep the notation $F,A,Q_P$ of Section~\ref{sec:critical}.
Admissibility in $\Zp$ requires unit denominators. An exact
solution means an admissible $P$ with $F_{\bfx}(P)=0$ in
$\Zp^4$.

\begin{lem}\label{lem:disc}
There is a fixed nonzero integral polynomial $\Delta(\bfx)$,
divisible by $6hgkl(h-g)(h+g)$ and independent of the unit
$a$, with the following properties. Let
$s=\vp(\Delta(\bfx))<\infty$.
\begin{enumerate}
\item If $F_{\bfx}(P)=0\bmod p^{s+1}$, then
$\vp(\det A_{\bfx}(P))\le s$.
\item At an exact solution let $P(X)$ be the implicit
branch through $P$ and $f^*(X)=f_X(P(X))$.
Write $c_i(\bfx,P)$ for the coefficient of $u^i$ in
$f^*(\bfx+u e_k)$, with $e_k=(0,0,1,0)$. For $i=2,3,4$
we have $\vp(c_i(\bfx,P))\le s$.
\end{enumerate}
\end{lem}
\begin{proof}
First work over $\Q(h,g,k,l)$ with $a=1$. At an admissible
solution the equations for $w,b$ in the gradient give $z$
and a sign. With $t$ as coordinate in place of $w$, they
determine $z,b$ by simple roots. The remaining two equations
give the separable cubic or quartic and a simple square root
in \eqref{eq:twoeqns}. Each substitution has invertible
linearisation at a solution, including elimination of $y^2$
using $k\ne0$. Thus the Hessian is invertible there.

On each branch $\partial_k f^*=y$. None of the first three
derivatives of $y$ with respect to $k$ vanishes identically.
Otherwise $y$ would be a polynomial in $k$ with coefficients
in an algebraic closure of $\Q(h,g,l)$. Indeed the constants
of the extended derivation are algebraic over the constant
field, by differentiating the minimal polynomial in
characteristic zero. Now integrate successively. But
$t=(ky^2+D)/C_\epsilon$ would be rational over this enlarged
constant field, contradicting the degree of the map in
\eqref{eq:maps}.

In the coordinate ring with the admissible denominators
inverted, each $c_i$ in the statement is given by implicit
differentiation as an integral numerator divided by a fixed
integer, a power of the determinant and units. For each of
the three numerators and the determinant in turn, call it
$U$, the equations $U=F=0$ have no admissible solution over
the algebraic closure of the generic field. The
Nullstellensatz and clearing denominators in $\bfx$ give
\[
            \Delta_U(\bfx)=R_U U+\sum_{j=1}^4 S_{Uj}F_j
\]
with $\Delta_U$ integral and nonzero and with integral
coefficients in the ring localised only at the admissible
denominators. Use the product of these polynomials and the
prescribed factors for $\Delta$. The valuation of each
$\Delta_U$ is at most $s$, giving both claims. For a general
unit $a$ work in an extension containing $\sqrt a$ and put
$y=\sqrt a\, y'$, $z=\sqrt a\, z'$. This makes the phase
$\sqrt a$ times that for $a=1$. The change and the multiplier
involve only units, so the valuation bounds are unchanged.
\end{proof}

\subsect{Following a critical point}
Write $\nu=2j+\tau$, $\tau=0,1$, and suppose
\begin{equation}\label{eq:precision}
                      0\le s<\nu/10000 .
\end{equation}
This generous separation of precisions will be convenient
also in the leading coefficient estimate. Every stationary
point modulo $p^j$ is congruent modulo $p^{j-s}$ to a unique
exact solution by Lemma~\ref{lem:disc} and Hensel's lemma.
Indeed a Newton step from residual valuation at least $i>2s$
has valuation at least $i-s$ and the new residual has valuation
at least $2(i-s)$. The determinant keeps its valuation.
Uniqueness in the ball of radius $p^{-s-1}$ follows by
Taylor expansion and the adjugate. There are at most fourteen
exact solutions, by \eqref{eq:twoeqns} over $\Qp$.

For a vector use the minimum valuation of its components.
Fix an exact solution $P$. For $\vp(z_0)>2s$ the implicit
branch has a convergent expansion
\begin{equation}\label{eq:implicit}
          P(\bfx+z_0)=P+\sum_{i\ge1} P_i(z_0)
\end{equation}
in homogeneous polynomials of degree $i$ with coefficients
of valuation at least $-(2i-1)s$. To see this, solve the
power series equations by homogeneous degree. At degree one
the inverse matrix costs at most $s$ digits. At the next
orders, in the expansion of $F$, a product of $u\ge2$ factors
of positive degrees adding up to $i$ costs at most
$(2i-u)s$ digits by induction, including coordinates of
$z_0$ as factors of degree one. Solving the linear equation
costs at most $s$ further digits. This proves the claimed
bounds and convergence. The corresponding expansion of $f^*$
has coefficients of valuation at least $-2is$ in degree $i$.

An increment of valuation $L>2s$ therefore moves the point by
a vector of valuation at least $L-s$. The inverse translation
and uniqueness give a bijection of exact solutions.
Expanding a second time by the binomial theorem gives
\begin{equation}\label{eq:lipschitz}
 \vp\big(c_d(\bfx+z_0,P(\bfx+z_0))-c_d(\bfx,P)\big)
                         \ge L-2(d+1)s \quad (d\le4).
\end{equation}
Here the valuation of $\Delta$ is unchanged since $L>s$.

\begin{lem}\label{lem:lift}
Under \eqref{eq:precision},
\begin{align}
  T_{p^\nu}(\bfx)&=\sum_{P\ {\rm exact}}\omega(\bfx,P)
                              e_{p^\nu}(f_{\bfx}(P)),\notag\\
  \omega(\bfx,P)&=p^{-2\tau}
     \sum_{\substack{v\bmod p^{s+\tau}\\ A_{\bfx}(P)v=0\bmod p^s}}
                            e_{p^{2s+\tau}}(Q_P(v)).               \label{eq:amplitude}
\end{align}
The coefficient has modulus at most $p^{6s}$ and stays
constant along each corresponding branch for displacements
of valuation at least $3s+1$.
\end{lem}
\begin{proof}
Sum first over the last $j$ digits as in Lemma~\ref{lem:ppcrit}.
This leaves stationary classes modulo $p^j$ with representatives
modulo $p^{j+\tau}$ and a factor $p^{-2\tau}$. The representatives
are exactly $P+p^{j-s}v$ for the points and vectors in
\eqref{eq:amplitude}. Indeed $2(j-s)\ge j$ makes the
gradient condition linear in $v$, and $3(j-s)\ge 2j+\tau$
makes the phase quadratic. The value in \eqref{eq:amplitude}
does not depend on the representative of $v$ on this set.
Use the trivial character for modulus one.

For $s=0$ the coefficient has modulus one, using a
nondegenerate quadratic sum if $\tau=1$ (then $p>3$ since
$6\mid\Delta$). For $s\ge1$ it is bounded by
$p^{4s+2}\le p^{6s}$. The stated displacements preserve
both the point and the parameters modulo $p^{2s+1}$ by
\eqref{eq:implicit}, and hence the coefficient.
\end{proof}

\subsect{Two choices of progression}
For an integer $r\ge1$ and a step $u$ divisible by $p^{r+4s}$,
let the frequencies move by $u$ times integral linear forms
in any number of variables. Each term in
\eqref{eq:amplitude} gives its fixed coefficient times the
exponential of a polynomial of degree at most
$\lfloor(\nu-1)/r\rfloor$. Indeed a term of degree $i$
in the critical value has valuation at least $i(r+2s)$
after the substitution. In particular for fixed $D\ge4$
we can use $r=\lceil\nu/D\rceil$ to get degree at most $D$.

To keep the denominator of a leading coefficient large, use
instead
\begin{equation}\label{eq:leadingr}
 r_\nu=\begin{cases}1&\nu=5,\\ \lceil\nu/4\rceil&\nu\ne5,\end{cases}
 \quad d_\nu=\lfloor(\nu-1)/r_\nu\rfloor,\quad
 b_\nu=\nu-d_\nu r_\nu .
\end{equation}
For all $\nu\ge3$ we have
\[
  r_\nu\le\nu/3,\qquad d_\nu\in\{2,3,4\},\qquad
                  \nu/13\le b_\nu\le r_\nu .
\]
For $\nu\ge10$ one has $d_\nu=3$ and $b_\nu\ge(\nu-9)/4$,
which suffices from $\nu=13$ onwards. For $3\le\nu\le12$,
in order, $b_\nu$ is $1,1,1,2,1,2,3,1,2,3$.

\begin{lem}\label{lem:leading}
Suppose \eqref{eq:precision} holds and $\vp(u)=r_\nu+4s$.
In the direction $u e_k$ the coefficient of degree $d_\nu$
of the phase in $\R/\Z$ has reduced denominator dividing
$p^{b_\nu}$ and at least $p^{b_\nu/2}$. The list of these
coefficients over exact solutions is determined by
$\bfx\bmod p^{b_\nu}$ for fixed $u$. If the frequencies
are all multiplied by a unit $\lambda$ and the new point
has the same $s$, the list is multiplied by
$\lambda^{-d_\nu}$ modulo $p^{b_\nu}$.
\end{lem}
\begin{proof}
The coefficient in question is
\begin{equation}\label{eq:leading}
 \frac{(u/p^{r_\nu+4s})^{d_\nu}\,p^{4d_\nu s}
                      c_{d_\nu}(\bfx,P)}{p^{b_\nu}}\pmod1 ,
\end{equation}
where the integral $p$-adic numerator is reduced modulo
$p^{b_\nu}$. By Lemma~\ref{lem:disc} and \eqref{eq:implicit}
the numerator has valuation between zero and $(4d_\nu+1)s$,
strictly less than $b_\nu/2$. This gives the size.
By \eqref{eq:lipschitz} the numerator is unchanged at the
required precision for increments of valuation at least
$b_\nu$, since $b_\nu>2s$ and $4d_\nu\ge2(d_\nu+1)$.
Finally, dilation of $\bfx$ by $\lambda$ is accompanied in
\eqref{eq:ppf} by
\[
          (w,b,y,z)\longmapsto
                 (\lambda w,\lambda b,y/\lambda,z/\lambda).
\]
The phase is unchanged. An increment along $e_k$ is
therefore divided by $\lambda$ in the original coordinates,
giving the last assertion. We do not require homogeneity
of $\Delta$.
\end{proof}

\section{When high prime powers predominate}\label{sec:large}

The intervals of frequencies have length larger than
$q^{1/3}$ by a power. Our choice \eqref{eq:leadingr} will
make the modulus controlling the leading coefficients at
most $q^{1/3}$. Thus these coefficients can be averaged
over complete residue classes, even though the original
four frequencies are short.

\begin{prop}\label{prop:large}
Fix $1/3<\theta\le1/2$. There are $\kappa,c>0$ depending
only on the margin above $1/3$ such that if $U=q/\vhigh$
satisfies $U\le q^\kappa$ and $|I|,|J|\le q^{1-\theta}$,
then $G_q(I,J)\ll q^{-c}$.
\end{prop}
\begin{proof}
Put $V=\vhigh$, so $q=UV$. Take
$\kappa<\min(1/100,(\theta-1/3)/6)$ positive and
$W=\lfloor q^{\kappa/200}\rfloor$. Use \eqref{eq:fourth}
with radii $H=K=\lfloor q^\theta/5\rfloor$ and let $\avg$
denote the normalised sum on the doubled box of frequencies
as in Lemma~\ref{lem:Z}. Take a small $\epsilon>0$, to be
fixed last. By that lemma with the polynomial of
Lemma~\ref{lem:disc}, the part with
$B=(V,\Delta(\bfx))>q^\epsilon$ saves a power by H\"older.
Fix $B$ among the other divisors.

\subsect{Choosing the degree}
In $V$ put aside the powers $p^\nu$ with
$s_p=\vp(B)\ge\nu/10000$, of product at most $B^{10000}$.
Group the remainder by $d_\nu=2,3,4$ in \eqref{eq:leadingr}.
Take $d$ the largest degree for which the product in the
group is at least $q^\kappa$. There is such a group for
$\epsilon$ sufficiently small since $V\ge q^{1-\kappa}$.
Put aside also the groups of higher degree, whose product
is at most $q^{2\kappa}$. Write $E$ for the product of all
the powers put aside and $\mathcal P$ for the primes of the
group of degree $d$.

Use the step
\[
          u=U E \prod_{p^\nu\ppdiv V/E}p^{r_\nu+4s_p}.
\]
It is at most $q^{1/3+3\kappa+10004\epsilon}$, so $uW\le H$
for large $q$. All factors at $UE$ are unchanged by translating
$k$ by a multiple of $u$. At the primes of $V/E$ the valuation
of $\Delta$ is preserved since $r_\nu+4s_p>s_p$. Thus the
condition $(V,\Delta)=B$ is invariant under the translation.

Average $k\mapsto k+u w$ over $1\le w\le W$. By
Lemma~\ref{lem:lift} the product at $V/E$ is a sum of
$q^{o(1)}$ exponentials of polynomials of degree at most $d$,
with respective multipliers of modulus at most $B^6$.
The coefficient $\alpha\in\R/\Z$ of degree $d$ is the sum
of the terms \eqref{eq:leading} for $p\in\mathcal P$,
since the centre phase has degree one. Its reduced denominator
$D$ satisfies
\begin{equation}\label{eq:DQ}
 D\mid Q=\prod_{p\in\mathcal P}p^{b_\nu},\qquad
 D\ge\sqrt Q\ge q^{\kappa/26},\qquad Q\le q^{1/3},
\end{equation}
by Lemma~\ref{lem:leading} and coprimality.

\subsect{Averaging over dilations}
For each quadruple modulo $Q$ satisfying the valuation conditions
at $\mathcal P$, form the list of all possible sums $\alpha$
of the leading coefficients at these primes. For the other
quadruples use the empty list. This is well defined by
Lemma~\ref{lem:leading}. Conditions at other primes may be
dropped for upper bounds. For any integer $t$ with
$0<|t|\le24W^3$ we have
\begin{equation}\label{eq:orbit}
 Q^{-4}\sum_{\bfx\bmod Q}\sum_{\alpha\ {\rm in\ list}}
      \min\left(1,\frac1{W\|t\alpha\|_{\R/\Z}}\right)
                           \ll q^{o(1)}/W ,
\end{equation}
where we take the value one when $t\alpha=0$ in $\R/\Z$.

Indeed, partition into orbits under multiplication by units.
Take a representative with nonempty list if one exists.
Averaging over $\lambda\in(\Z/Q)^*$ traverses its orbit
uniformly. Wherever the new list is nonempty it is obtained
by multiplying the original one by $\lambda^{-d}$, by
Lemma~\ref{lem:leading}. To apply that lemma take the dilated
$p$-adic vector as a lift, since $s_p<b_\nu$ at every
prime in $\mathcal P$. If the new list is empty we may use
the same dilated list as an upper bound in this positive sum.

For each $\alpha$ the denominator of $t\alpha$ is
$D'=D/(D,t)\ge q^{\kappa/26}/(24W^3)\gg W$.
Reduction of the units modulo $D'$ is uniform. Raising to
power $-d$ has fibres of size $(D')^{o(1)}$ by the bound
for fixed order roots in unit groups of prime power moduli.
Bounding by the sum over all residues modulo $D'$ therefore
costs
\[
                \ll q^{o(1)}\left(1/D'+\log(2D')/W\right)
\]
for the average of each term. There are $q^{o(1)}$ terms in
the list. This proves \eqref{eq:orbit}. Since $Q\ll H$,
the same bound holds for $\avg$ by counting representatives
of each residue.

\subsect{Differencing}
For a given $\alpha$ let $R(\alpha)$ be the supremum of
\[
        W^{-1}\abs{\sum_{w\in J_0} e(\alpha w^d+P(w))}
\]
over intervals $J_0\subset[1,W]$ and real polynomials $P$
of degree less than $d$. Weyl differencing gives
\[
 R(\alpha)^{2^{d-1}}\ll
 \frac1W+\frac1{W^{d-1}}\sum_{1\le h_1,\ldots,h_{d-1}\le W}
  \min\left(1,\frac1{W\|d!h_1\cdots h_{d-1}\alpha\|_{\R/\Z}}\right).
\]
To see this, open the square using differences and apply
Cauchy before each subsequent opening. Each zero difference
costs $O(1/W)$ after normalisation, and either sign gives
the same bound. The intersection of translated intervals
is an interval. At the last step use the geometric sum with
the displayed slope.

Let $R_*(\bfx)$ be the maximum on the list, taken to be zero
for an empty list. Bounding the maximum of powers by their
sum, and using \eqref{eq:orbit}, gives
$\avg R_*^{2^{d-1}}\ll q^{o(1)}/W$. By partial summation for
the triangular weight of $k$, the contribution to the trace
for this $B$ is bounded by
\[
                  q^{6\epsilon+o(1)}\avg Z(\bfx) R_*(\bfx),
\]
since all factors at $UE$ are unchanged. Decrease $\eta$
in Lemma~\ref{lem:Z} if needed to ensure $(1+\eta)/\eta\ge8$.
By H\"older and $R_*\le1$ the cost is
$\ll q^{6\epsilon+o(1)}W^{-\eta/(1+\eta)}$. Choose
$\epsilon$ sufficiently small. Summing over the divisors $B$
and taking fourth roots proves the proposition.
\end{proof}

\section{Combining the local estimates}\label{sec:mixed}

Consider the splitting $q=Qm_0$ of Theorem~\ref{th:factor}.
We will use a translation moment modulo a large divisor
of $m_0$. The cost of the other factors is paid in the step
of the translation, which we can take to be a multiple of
$\rad Q$ only slightly larger than $\rad Q$ on a logarithmic
scale. At a prime square, for example, a multiple of $p$
already turns the variation of each critical value into a
linear phase.

\begin{prop}\label{prop:mixed}
Suppose $(Q,m_0)=1$, $m_0$ is cube-free, and with the
exponents of \eqref{eq:thresholddef} assume
\begin{equation}\label{eq:mixedrange}
  1/3<\theta\le1/2,\qquad
  \lambda<1,\qquad \rho<\theta,\qquad
        4\theta>\tfrac32(1-\lambda)+\rho .
\end{equation}
For $|I|,|J|\le q^{1-\theta}$ we have
$G_q(I,J)\ll q^{-c}$ with $c>0$ depending only on the
margins in the strict inequalities.
\end{prop}
\begin{proof}
Put $H=K=\lfloor q^\theta/5\rfloor$ in \eqref{eq:fourth}
and take $0<\eta<\theta-1/3$ as in Lemma~\ref{lem:Z}.
We specify the order in which the constants are chosen.
The linear forms used below will have coefficients at most
$C=\lceil q^\alpha\rceil$, where $100\alpha>0$ is smaller
than each strict margin in \eqref{eq:mixedrange}. Choose a
degree $D\ge4$ with $1/D<\alpha/10$ and then $n$ such that
\[
             (C_D+1)/(2n)<\alpha/10,\qquad
                        b=6n\ge 2(1+\eta)/\eta
\]
with $C_D$ from Proposition~\ref{prop:three}. Lastly take
$\epsilon>0$ with $20000\epsilon<\alpha/10$ and
$6\epsilon<\alpha/(10b)$. Put $W=\lceil q^{1/(2n)}\rceil$.

\subsect{The factors outside the moment}
For a frequency quadruple $\bfv=(h,g,k,l)$ let
$V=\vhigh$ and $B=(V,\Delta(\bfv))$ with $\Delta$ from
Lemma~\ref{lem:disc}. Since $m_0$ is cube-free, $V\mid Q$.
Discard $B>q^\epsilon$ by Lemma~\ref{lem:Z} and H\"older.
For each remaining $B$, form a number $A$ supported on
$Q$ by taking the following factor at $p^\nu\ppdiv Q$,
where $s_p=\vp(B)$:
\[
 \begin{cases}
     p & \nu\le2,\\
     p^\nu & \nu\ge3,\quad s_p\ge \nu/10000,\\
     p^{\lceil\nu/D\rceil+4s_p} & \nu\ge3,\quad s_p<\nu/10000 .
 \end{cases}
\]
Thus $A\le q^{\rho+1/D+10004\epsilon}$. For any displacements
by integral linear forms with coefficients divisible by $A$,
the conditions defining $B$ are unchanged. The factors in
the second line are constant under the displacements.
By Lemma~\ref{lem:lift} and the first progression choice
following it, the factors in the last line give a sum of
polynomial phases of degree at most $D$, with respective
multipliers bounded by $p^{6s_p}$ at $p$.

Let $B_1$ be the product of those powers $p^\nu\ppdiv q$
with $\nu\le2$ for which $p$ is too small for
Proposition~\ref{prop:three} or divides $hg(h-g)(h+g)l$.
In the second case below we will also include primes of this
type dividing a chosen primitive form $L(h,g)$.
For fixed $B_1$, \eqref{eq:badprop} gives proportion
$\ll q^{o(1)}(B_1^{-1/2}+H^{-1})$. Thus discarding
$B_1>q^\epsilon$ saves a power by Lemma~\ref{lem:Z}.
When using the forms this step is taken after opening
their counting weight as explained below.

For fixed remaining $B,B_1$ put
\[
   m=m_0/(m_0,B_1),\qquad A_0=A B_1,\qquad
                 A_0\le q^{\rho+\alpha/2},\qquad (A_0,m)=1 .
\]
Translate by multiples of $A_0$. The factors of $B_1$ are
constant. At the prime divisors of $Q$ outside $B_1$ with
$\nu\le2$, regularity is preserved. A factor at a prime
is constant. At a prime square \eqref{eq:evensum} expresses
the variation as at most fourteen linear phases, since the
displacement is divisible by $p$ and each stationary point
modulo $p$ is unchanged. For the primes of $m$ include
regularity in the function \eqref{eq:localL} by extension
by zero. Thus when undoing the translation we keep the
test for $B$ and all tests at primes outside $m$ on the
base point. At primes of $m$ we impose $p\nmid hg(h-g)(h+g)l$
only at the translated point. If $L$ is used, its value
will be invariant under the displacement, so its unit
condition at $m$ is imposed on the base point.

Consequently, the factors outside $m$ give at most $q^{o(1)}$
polynomial phases, which we can absorb into the last maximum
of Proposition~\ref{prop:three}. Their total absolute
coefficient is at most
\begin{equation}\label{eq:outside}
                         q^{6\epsilon+o(1)} Z(\bfv),
\end{equation}
with $Z$ evaluated at the base point of the translation,
since it bounds the product of the unchanged factors.

\subsect{If $2\theta>1-\lambda+\alpha/2$}
Independently translate $h,g,k$ by $A_0 w_i$,
$1\le w_i\le W$. These displacements have size at most $H$.
For each fixed $l$, necessarily a unit modulo $m$, divide
the frequencies by $l$ at $m$. The step $A_0/l$ is a unit.
We are on section I. As in Section~\ref{sec:unequal}, for
the change of variables keep the tests at primes of $B_1$ and
at $V$, while the conditions at $m$ are in the translated
function. Partial summation gives the maximum $R$ in
\eqref{eq:Rmax}. Its normalisation accounts for the average
over the translations.

For a fixed $l$, the three parameters have multiplicities
$O((1+H/m)^3)$. By \eqref{eq:threemoment}, summing also over
$l$, the mean on the enlarged box of the $b$-th power of
the maximum is
\[
      \ll q^{o(1)} W^{C_D}\left(m^{3/2}/H^3+m^{-3/2}\right)
                             \ll q^{-\alpha/2+o(1)}
\]
since $q^{1-\lambda-\epsilon}\le m\le q^{1-\lambda}$.
By \eqref{eq:outside} and H\"older with $1+\eta$ for $Z$
and the conjugate exponent, at most $b$, for $R$, the cost
in the trace is $\ll q^{6\epsilon-\alpha/(2b)+o(1)}$.

\subsect{If $2\theta\le1-\lambda+\alpha/2$}
Use Lemma~\ref{lem:choices} with $C$ as chosen above,
\[
                 R_0=10 C^2 q^{\rho+\alpha/2} W
\]
in place of $R$, and primes $R_0<P\le2R_0$ not dividing $q$.
We have $CR_0/H\ll q^{-\alpha}$ and
$R_0 m_0^{3/2}/H^4\ll q^{-\alpha}$ with room to spare by
\eqref{eq:mixedrange}. We will move $h$ and $g$ as well as
$k$. Therefore the normalisation $1/N(h,g)$ used in
Theorem~\ref{th:shiftdiv} would introduce a weight varying
with the translation.

Instead multiply each summand in the trace by $N/M_0$ before
opening the count. The error saves a power since $N/M_0-1$
saves a power in mean square and is $O(q^{o(1)})$ everywhere.
Indeed bound its moment of order $(1+\eta)/\eta$ by these
two bounds, then apply H\"older with $Z$. Now open $N$ with
constant weight $1/M_0$. For fixed $L$ each quadruple has at
most $O(\log q)$ choices of primes dividing $L(h,g)\ne0$.
This also justifies the removal of large $B_1$ described
above after including the primes of $L(h,g)$.

For each choice $L=a_1h+a_2g$, $P$, put $u=A_0 L/P$
and translate the quadruple by
\begin{equation}\label{eq:move}
                     u(a_2w_1,-a_1w_1,w_2,w_3).
\end{equation}
For fixed values of $B,B_1,L,P$, work on each fibre of
$L(h,g)$, which is preserved by this substitution. The step
is constant there and $0<|u|\le H/(CW)$. The selection of
$B_1$ ensures $u$ is a unit modulo $m$. After division by
$u$ at $m$, the section $a_1h'+a_2g'=P/A_0$ is of type II.
An origin exists by primitivity. In these coordinates the
displacement is just $\bfw$. The two shifted triangular
weights depending on $w_1$ have product of supremum and total
variation each $O(H^{-2})$, by the variation bound for a
product. Thus partial summation again gives \eqref{eq:Rmax}
with the same cost \eqref{eq:outside}.

For fixed $B,B_1,L,P$, two quadruples giving the same
parameters satisfy
$\bfv\widetilde u=\widetilde{\bfv}u\bmod mA_0$,
since the steps are multiples of $A_0$ coprime to $m$.
Now $m A_0\ge m_0$ and $4H^2/(CW)<m_0$ by the condition
of this case. Thus the equalities hold over $\Z$.
The count of proportional pairs in
Theorem~\ref{th:shiftdiv} gives $\sum\nu^2\ll S_0 q^{o(1)}$
for the multiplicities with labels including $B,B_1,L,P$,
where $S_0=C^2H^4$. We have used here that $L$ remains
nonzero as an integer, so there are at most $C^2 q^{o(1)}$
choices per quadruple, also on the enlarged box.
The same fact bounds the moment of $Z$ with these choices.
The sum without multiplicities of the $b$-th powers of
the maxima is
\[
                 \ll q^{o(1)} C^2 R_0 W^{C_D} m_0^{3/2}.
\]
After division by $S_0$ this is $\ll q^{-\alpha/2+o(1)}$.
Using \eqref{eq:twoholder} with $p=1+\eta$ gives the same
bound $O(q^{6\epsilon-\alpha/(2b)+o(1)})$ for the trace
as before. The divisor choices cost $q^{o(1)}$ in both
cases. Taking fourth roots proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:main} and~\ref{th:factor}]
First take $Q=\vhigh$, so $\rho\le\lambda/3$ and
\[
           \tfrac38(1-\lambda)+\rho/4
                           \le\tfrac38-\tfrac7{24}\lambda .
\]
For $\theta=\max(1/3,3/8-7\lambda/24)+\eps$,
temporarily reducing the margin here to at most $1/24$
without changing any divisor condition, use
Proposition~\ref{prop:mixed} when $m_0\ge q^\kappa$.
Here $\kappa$ is a small positive constant from
Proposition~\ref{prop:large}, which applies otherwise with
$\theta=1/3+\eps$. This proves the general $5/8$ bound
and the assertion for $\vhigh\ge q^{1/7}$.

Consider any factorisation in Theorem~\ref{th:factor}.
If $\vhigh\ge q^{1/7}$ the bound with $2/3$ suffices.
Otherwise the factors of $Q$ outside $\vhigh$ have exponent
at most two. Thus
\[
           \lambda\le\log_q\vhigh+2\rho<1/7+3/4=25/28 ,
\]
so $m_0>q^{3/28}$. Apply Proposition~\ref{prop:mixed}
with $\theta=\theta_0+\min(\eps,1/24)$.

For a cube-free $q$ and $d$ as in part~2 of
Theorem~\ref{th:main}, take $Q$ to consist of the full
prime powers of $q$ supported on $d$. With
$\rho_d=\log_q d$ we have $\rho\le\rho_d\le\lambda$.
Hence $\theta_0\le\max(1/3,\rho_d,3/8-\rho_d/8)
\le1/3+\eps/2$. For $\eps\le1/24$ use
Theorem~\ref{th:factor} with margin $\eps/2$, and for
larger $\eps$ use the general $5/8$ bound, retaining the
preceding argument at equality. In part~3 take $Q=d^2$.
Then $\lambda=2\rho$ and $\theta_0=1/3$ since
$1/12\le\rho\le1/3$. The assertion on progressions follows
by the changes of variable in Section~\ref{sec:ratios}.
\end{proof}

\section{Two smooth variables in arithmetic progressions}\label{sec:progressions}

The matrix estimate can now be used at every modulus in
Theorem~\ref{th:progressions}. To see precisely where a
divisor of the modulus enters, we keep the common factors
of the two Poisson frequencies in the calculation. An
additional small factor of the modulus will only need to be
set aside for the explicit bounds and
Corollary~\ref{cor:continuous}.

\subsect{Completion}
For integers $h,j'$ write
\[
 S(h,j';q)=\st_{w\bmod q}e_q(hw+j'/w),\qquad S(h,j';1)=1.
\]
We use the Fourier transform
$\widehat f(t)=\int_{\R}f(x)e(-tx)\dd x$.
For every fixed integer $i\ge0$, integration by parts
and the support condition give
\[
 |\widehat f(t)|+|\widehat g(t)|\ll_i X^{o(1)}(1+|t|)^{-i}.
\]
In all choices of the denominators we have
$\|\gamma\|_1\le\sqrt{Y+1}\|\gamma\|_2\ll YX^{o(1)}$.
For $(y,q)=1$, first fix $m\bmod q$ in
\eqref{eq:discrepancy}. The class of $n$ is then determined
when $m$ is a unit. Apply Poisson summation in both variables
and sum over the class of $m$. Every term with either
frequency zero is independent of $a$, by permutation of the
units. Since the main term in \eqref{eq:discrepancy} is the
mean over all reduced classes, it suffices to bound
\begin{equation}\label{eq:poisson}
 \frac{AB}{q^2}\sum_{\substack{y\sim Y\\(y,q)=1}}\gamma_y
  \sum_{hk\ne0}\widehat f(hA/q)\widehat g(kB/q) S(h,ak/y;q)
\end{equation}
uniformly in $a$. This also bounds the mean that must be
subtracted from these modes. We may suppose $q\ge2$.
For any small fixed $\zeta>0$ truncate to
\[
           0<|h|\le X^\zeta q/A,\qquad
           0<|k|\le X^\zeta q/B
\]
with error $O(X^{-100})$, taking $i>2+105/\zeta$ in the
decay estimate and using $|S(h,j';q)|\le q$. If either interval is empty we are done.

By the Weil bound $|S(h,j';q)|\le \tau(q)\sqrt{q(h,j',q)}$
with $\tau(q)$ the divisor count \cite[Chapter 11]{IK}, \eqref{eq:poisson} is
$\ll X^{2\zeta+o(1)}Y\sqrt q$, apart from the truncation
error. Indeed the common divisors $e$ of the two nonzero
frequencies cost at most $\sum_{e\mid q}\sqrt e/e^2$ in
this bound. We use this for $q\le X^{0.44}$, since
$Y\le X^{1/3}$ and $1/3+1.5(0.44)<1$ throughout.

\subsect{Selberg's identity}
We use Selberg's identity at an arbitrary modulus. We recall
the prime power argument of Harcos and K\'arolyi
\cite[(2) and Lemmas 1--2]{HK}. See also Xi \cite[(1.1)]{XiS}
for a proof by orthogonality. The identity is
\begin{equation}\label{eq:common}
 S(u,v;Q)=\sum_{e\mid(u,v,Q)}e\,S(1,uv/e^2;Q/e).
\end{equation}
At a prime power, if either frequency is a unit the identity
follows by a change of variable, with inversion if needed.
At $Q=p$ when both are divisible by $p$ it is $p-1=-1+p$.
At $Q=p^j$, $j\ge2$, if both are divisible by $p$ the left
hand side is $p S(u/p,v/p;p^{j-1})$. On the right the term
$e=1$ vanishes by summing the top digit of the unit variable.
This proves the formula by induction. At coprime factors
$Q=Q_1Q_2$, the frequencies at $Q_1$ on the left are
both divided by $Q_2$. For $e=e_1e_2$ with $e_i\mid Q_i$
the product argument at $Q_1/e_1$ becomes $uv/(e_1Q_2)^2$,
exactly the one on the right after Chinese scaling by
$(Q_2/e_2)^{-2}$. The other factor works in the same way.

\subsect{The two intervals after completion}
Let $q>X^{0.44}$ and write $q=dq_0$ with $(d,q_0)=1$
and $d\le X^\eta$. We use $d=1$, $d=\vhigh$ or $d=q_*$
as specified below. Write $K_1(c)=1$. By \eqref{eq:common}
on the factor $q_0$,
\begin{align}
 S(h,ak/y;q)
  = S(h/q_0,ak/(yq_0);d)
        \sum_{e\mid(h,k,q_0)}e\sqrt{q_0/e}\,
         K_{q_0/e}\left(\frac{a(h/e)(k/e)}{d^2y}\right).
                                                 \label{eq:removee}
\end{align}
For the factor at $q_0$ take lifts of the two arguments
as multiples of $h,k$ respectively, with the inverses of
$d,dy$ taken modulo $q_0$. No coprimality between $e$
and $q_0/e$ is needed.

Put $H=q^2/(AB)=q^2Y/X$. In a nonempty term let
$h=eh'$, $k=ek'$, $r=q_0/e$. Then
\begin{equation}\label{eq:rbound}
 e\le X^\zeta\sqrt H,\qquad
                  r\ge X^{-\eta-\zeta}\sqrt{X/Y}.
\end{equation}
Fix the residue class of $y\bmod d$ and bound its complete
sum factor in \eqref{eq:removee} by $d$. After dividing that
factor by $d$, group the frequencies by $x=h'k'$.
Their coefficient is independent of $y$ in the chosen class
and is $O(X^{o(1)})$ by the divisor bound since $x\ne0$.
Keep the condition $(y,q)=1$ in the other coefficient.
The two Euclidean norms at modulus $r$ are at most
\[
                  X^{\zeta+o(1)}\sqrt H/e,
                         \qquad X^{o(1)}\sqrt Y ,
\]
provided $X^{2\zeta}H/e^2$ and $2Y$ are below $r/3$.
Indeed $|x|\le X^{2\zeta}H/e^2$, and the $y$ in an interval
or progression of cardinality at most $Y+1$ remain distinct
modulo $r$ since the step is a unit. Dividing by this step
simply changes the unit in the matrix. For the numerical
bounds we use $y\sim Y$ and the actual radius $2Y$.

If the norm of the matrix $K_r(ax/(d^2 y))$ on the two
intervals is $\sqrt r\,G$, then the contribution of $e$
to \eqref{eq:poisson}, summing the at most $d$ classes, is
bounded up to $X^{o(1)}$ by
\begin{equation}\label{eq:productcost}
 \frac{AB}{q^2}\,d^2 e\sqrt r\,
          \frac{X^\zeta\sqrt H}e\,\sqrt Y\,\sqrt r\,G
           = X^\zeta\frac{d\sqrt X}e\,G .
\end{equation}
In particular dividing by $X/q$ gives the relative bound
\begin{equation}\label{eq:relative}
                     X^{\zeta+o(1)}\frac{dq}{e\sqrt X}\,G .
\end{equation}
We always have $G\le1$ by \eqref{eq:unitary}.

\begin{proof}[Proof of Theorem~\ref{th:progressions}]
Take $d=1$, $\eta=0$ and decrease $\xi$ to at most $1/100$.
In the general case use $\theta_0=3/8$, and in the factored
case use \eqref{eq:thresholddef}. Take $AB\ge
X^{(1+\theta_0)/2+\xi}$. Since $\theta_0\ge1/3$,
\[
   \max(Y,H)\le X^{1/3-\xi+2\delta},\qquad
                   r\ge X^{1/3+\xi/2-\zeta}.
\]
Thus the support requirement holds for small $\delta,\zeta$.
Fix a sufficiently small $\beta>0$ in terms of $\xi$ and
take $\delta,\zeta$ small compared to $\beta$. The bound
$G\le1$ suffices for $q<X^{1/2-\beta}$ or $e>X^\beta$.

Otherwise $r=X^{1/2+O(\beta)}$. In the factored case split
$r$ at $Q'=(r,Q)$. Its cofactor is still cube-free and
coprime to $Q'$. The exponents of $Q'$ and its radical
at $r$ differ from $\lambda,\rho$ by $O(\beta)$, since
\[
     Q/e\le Q'\le Q,\qquad
     \rad(Q)/e\le\rad(Q')\le\rad(Q).
\]
In either case the support lengths are at most
$r^{1-\theta_0-\xi}$ since
\[
         X^{2\zeta}\max(Y,H)
             \le X^{(1-\theta_0)/2-\xi+2\delta+2\zeta}.
\]
Theorem~\ref{th:factor} at $r$, or Theorem~\ref{th:main} if
the resulting threshold exceeds $3/8$ or no factorisation
is used, gives $G\ll r^{-c_1}$ with a margin of at least
$\xi/2$ in the lengths. Choose $\delta,\zeta$ small enough
to absorb $X^{\delta+\zeta+o(1)}$ in \eqref{eq:relative}.
The divisor count over $e$ and the logarithm in summing over
$q$ are absorbed by decreasing $c$. The case $\vhigh\ge q^{1/7}$
uses $Q=\vhigh$ in the original modulus and $\theta_0=1/3$,
as in the proof of Theorem~\ref{th:main}.
\end{proof}

\subsect{Moduli set aside for the quantitative estimates}
For any $q\le X^{0.501}$ one has
$|D(q,a)|\ll X^{1+o(1)}/q$ in the stated ranges.
Indeed for each unit $y$ there are $O(AB/q+1)=O(AB/q)$
possible products $mn\le4AB$ in the required class, each
with $X^{o(1)}$ representations. The expected count is
$\ll ABq^{-1+o(1)}$ as well. Use the bound on $\|\gamma\|_1$. For $d=\vhigh$ or $q_*$ the
sum over $d>X^\eta$ therefore costs
$O(X^{1-\eta/2+o(1)})$. Indeed each powerful integer can
be written as $b^2 c^3$ with $c$ squarefree. There are
$O(\sqrt W)$ such integers up to $W$, so the sum of their
reciprocals above $X^\eta$ is $O(X^{-\eta/2})$. The sum
of the cofactor reciprocals costs a logarithm.

\begin{proof}[Proof of Theorem~\ref{th:decimal}]
Take $0<\eta,\zeta<10^{-10}$. In all rows we have
$Y\le X^{1-w}$ and $r\ge X^{w/2-\eta-\zeta}$, so the support
requirement follows from $1-w+2\delta+2\zeta<w/2-\eta-\zeta$.

In the first row set $d=\vhigh$. The modulus $r$ is cube-free.
Use Corollary~\ref{cor:radius} with $n=32$ and
\[
  M=2X^{2\zeta}\max(\sqrt q,H),\qquad
  N=2X^{2\zeta}\max(\sqrt q,Y).
\]
Replacing $r$ by $q$ in the denominator of \eqref{eq:radius}
costs $(de)^{(5/2-1/(2n))/(24n+12)}$. The net power of $e$
in \eqref{eq:relative} is negative. The total relative bound
is therefore
\[
 \ll X^{2\eta+2\zeta+o(1)}\frac q{\sqrt X}
      \left(\frac{\max(\sqrt q,H)^2\max(\sqrt q,Y)^2}
                  {q^{5/2-1/(2n)}}\right)^{1/(24n+12)} .
\]
This grows with $q,Y$. At $q=X^{1/2+\delta},Y=X^{1-w}$
the maxima are $H=X^{2\delta}Y$ and $Y$. The condition for
a negative exponent before the small losses is
\[
 w>\frac{11}{16}+\frac1{16n}
       +\left(\frac32+\frac1{2n}+24n+12\right)\frac\delta4
       = 0.6914069140625 .
\]
The margin at $w=0.69141$ saves more than $10^{-8}$ in the
exponent of $X$ and absorbs the losses.

For the other rows set $d=q_*$. We have squarefree $r$.
Using \eqref{eq:relative} with $G=1$ suffices for
$q<X^{0.499999}$ or $e>X^{0.00002}$. Otherwise
\[
 X^{0.49997899}\le r\le X^{0.50001},\qquad
          R/X^{0.00002001}\le d'=(R,r)\le R.
\]
Use Theorem~\ref{th:shiftdiv} with divisor $d'$ of $r$,
$s=t$, $\tau=0$, $\kappa=0.000062$, $\gamma=0.000125$.
The table gives enclosing intervals for $\rho=\log_r d'$
by the preceding inequalities.
\[
 \begin{array}{c c c c}
 \toprule
   w&t&n& \rho\\ \midrule
  0.67852&0.35696&29&[0.200022,0.201]\\
  0.67050&0.34090&48&[0.3332,0.33346]\\
  0.67025&0.34042&29&[0.3279,0.3281]\\
 \bottomrule
 \end{array}
\]
In each case
$1-w+0.00002001<(1-t)0.49997899$ with margin greater
than $0.000006$, so the radii fit. In \eqref{eq:expdiv}
use the lower endpoint for $\rho$ in $A_1,A_2$, the upper
one in $t-\rho$, and the largest $v$ throughout. This gives
$\Delta_1>0.0000801$. Thus
\[
          G\ll X^{-0.49997899(0.0000801)/4+o(1)}
             \ll X^{-0.000010012+o(1)},
\]
which absorbs $X^{0.00001+\eta+\zeta+o(1)}$ in
\eqref{eq:relative}. This proves all rows after summing
over divisors and adding the moduli set aside above.
\end{proof}

\section{Divisor sizes and moving cutoffs}\label{sec:cutoffs}

\begin{proof}[Proof of Corollary~\ref{cor:continuous}]
Take $d=q_*$ in Section~\ref{sec:progressions}, so $r$ is
squarefree. We may decrease $\xi$ to at most $1/100$.
Take
\[
                       \theta=(3-\rho_0)/8+\xi .
\]
Choose $n$ sufficiently large and $\gamma,\kappa'$ small
enough in Theorem~\ref{th:shiftdiv}, using $\kappa'$ there
in place of $\kappa$. For $s=t=\theta$ its inequalities are
strict with fixed margins for $\rho$ in a neighbourhood of
$\rho_0$, since $\rho_0\le1/3$. Take the $\kappa$ of the
corollary and another small constant $\beta>0$ sufficiently
small for this neighbourhood. Take $\delta,\eta,\zeta$
sufficiently small compared with those constants and the
power saving.

As $Y\le X^{1/3-\xi}$, \eqref{eq:rbound} gives the required
support bounds. Use $G=1$ in \eqref{eq:relative} for
$q<X^{1/2-\beta}$ or $e>X^\beta$. In the remaining terms
\[
 r=X^{1/2+O(\beta+\eta+\delta)},\qquad
       \log_r (R,r)=\rho_0+O(\kappa+\beta+\eta+\delta)
\]
by $R/(de)\le(R,r)\le R$. Here $\log_r (R,r)$ denotes the
logarithm of the gcd. The support radii are at most
$r^{1-\theta}$, since
\[
 \max(Y,H)\le X^{5/16+\rho_0/16-\xi+2\delta},\qquad
             (1-\theta)/2=5/16+\rho_0/16-\xi/2.
\]
The fixed saving in $G$ beats
$X^{\delta+\eta+\zeta+o(1)}$ in \eqref{eq:relative}. The
treatment of large $q_*$ in Section~\ref{sec:progressions}
then gives the average as well.

For the individual assertion without the condition on $q_*$,
compare two choices in Theorem~\ref{th:factor}. Put
$v=\log_q\vhigh$ and $r_0=\log_q R$. With $Q=\vhigh$,
$\theta_0\le \max(1/3,3/8-7v/24)$. Enlarge $Q$ by all the
remaining full prime powers of $q$ supported on $R$.
Then $\lambda\ge r_0$ and $\rho\le\min(\lambda,r_0+v/3)$,
so $\theta_0\le\max(1/3,(3-r_0)/8,r_0+v/3)$. Use the
better bound, always at most $3/8$. The decreasing function
$3/8-7v/24$ and the increasing function $r_0+v/3$ intersect
at $v=(3-8r_0)/5$ with common value $(3+7r_0)/15$.
Consequently the chosen $\theta_0$ satisfies
\[
  \theta_0\le\max\left(\frac13,\frac{3-r_0}{8},
                  \frac{3+7r_0}{15}\right)
              \le 2w(\rho_0)-1+O(\kappa).
\]
Choose $\kappa$ small compared with $\xi$ and apply
Theorem~\ref{th:progressions} with margin $\xi/2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sharp}]
For the individual estimate first fix parameters and a
power saving $c_0>0$ in the smooth argument, including a
truncation parameter $\zeta>0$. We can allow smooth weights
supported in $[1/2,3]$ with $i$-th derivatives
$O_i(W^i)$ for $W=\lfloor X^\sigma\rfloor$,
$0<2\sigma<\min(c_0,\zeta)$, and coefficients of Euclidean
norm at most $\sqrt Y$. Indeed the derivative bounds enter only at
the truncation after \eqref{eq:poisson}. Integration by parts
$i$ times gives $O_i(W^i|t|^{-i})$ at $|t|\ge X^\zeta$,
sufficient for the same negligible tail by taking $i$ large.
For the retained frequencies we only need the $L^1$ bounds.

Use a nonnegative smooth partition of unity in the variable
$m/A$. When $A\ge W$ take translates at spacing $1/W$
of a bump with support of width $2/W$, retaining those
meeting $[1,2]$. Such bumps are obtained by normalizing the
integer translates of a smooth function supported on
$[-1,1]$ and positive in its interior, then rescaling.
The weights sum to one on $[1,2]$ and have the allowed
derivatives. When $A<W$ use a separate bump for each
integer $m$ in $[A,2A]$, equal to one there with radius
$1/3$ in the unscaled variable. This also meets the
derivative bounds. Use the same construction for $n/B$.
There are $O(W^2)$ products of weights.

Fix $q,a$ and choose a maximizing domain for each $y$.
By duality we need to bound $\sum_y\omega_y E_y$ uniformly
over $\omega_y\ge0$ with $\sum_y\omega_y^2\le Y$.
In particular $\sum_y\omega_y\ll Y$.
On the integer lattice take the products of bumps wholly
inside this domain and those meeting both the domain and
its complement. For each fixed product, the first selection
costs $O(X^{1-c_0}/q)$ in total discrepancy, by taking the
corresponding indicator times $\omega_y$ times the sign of
the desired discrepancy as the coefficient of $y$ in the
smooth estimate.
For the boundary selection, bound each of the two positive
measures on the part inside the domain by its mass on
the whole product of bumps. Their sum there is at most the
absolute discrepancy plus twice the expected mass.
The discrepancies again cost $O(X^{1-c_0}/q)$ per product,
using $\omega_y$ times the sign of its own discrepancy for
each selected $y$.

The expected mass on boundary products for each $y$ is
$O(X^{o(1)}AB/(qW))$. Indeed if $A,B\ge W$, the sides
of the rectangle and the monotone graph meet $O(W)$ grid
cells, including vertical segments at jumps of the graph.
The same bound holds for the number of boundary products,
by bounded overlap with the grid and the fact that their
supports extend only a bounded number of grid steps.
Each contains $O(AB/W^2)$ integer pairs. If $A<W$, fix
each integer $m$ separately. Its vertical section is an
interval, so only $O(1)$ boundary products occur on this
line, with $O(B/W)$ integers each. The case $B<W$ follows
by using horizontal sections, also intervals by monotonicity.
The two lengths cannot both be below $W$ in these ranges
for small enough $\sigma$. This proves the claimed mass
bound using $1/\varphi(q)\ll q^{-1+o(1)}$. After weighting
and summing over $y$ the cost is $O(X^{1+o(1)}/(qW))$.

Consequently $E_2(q,a)\ll W^2X^{1-c_0}/q+X^{1+o(1)}/(qW)$
for each modulus in the corresponding individual range.
For any remaining moduli in the averaged assertion, both positive
measures are bounded by their mass on the whole rectangle
before weighted summation over $y$. The same count per row as in
Section~\ref{sec:progressions} applies. This proves the
corollary.
\end{proof}

\section{A larger saving at the square root}\label{sec:shifts}

Near the square root we can work directly with the
bilinear form. We use a common multiplier in two translations,
one on either side of Cauchy's inequality. The coefficients
left after Cauchy can be large on a single translate. We
average their squared product over the translations, keeping
track of the multiplicity for each denominator separately.
This argument uses the pair family \eqref{eq:pairfamily}
and is independent of Proposition~\ref{prop:so}.

\begin{thm}\label{th:short}
Let $q\ge2$ be squarefree, $a$ a unit and $I,J$ arbitrary
intervals of lengths $1\le M,N\le q$. For $l\ge2$ even
and any positive integer $U\le N$ with
$U\lceil q^{1/l}\rceil\le M$,
\begin{equation}\label{eq:short}
 \frac{|\mathcal S_a(\alpha,\beta)|}
      {\sqrt{MN}\,\|\alpha\|_2\|\beta\|_2}
 \ll_l q^{o(1)}
       \left[\left(\frac UN\right)^{1/2}
          +\left(\frac q{UMN}+\frac1N\right)^{1/(4l)}\right]
\end{equation}
when both norms are positive. If either is zero the sum
vanishes. In particular for
$M,N\asymp\sqrt q$ we have
\[
           |\mathcal S_a(\alpha,\beta)|
            \ll q^{1/2-1/64+o(1)}\|\alpha\|_2\|\beta\|_2 .
\]
\end{thm}

\begin{proof}
Normalize both norms to one. Lift $I,J$ to integer intervals and extend
the weights by zero, including on the non-units for $\beta$.
Let $V=\lceil q^{1/l}\rceil$, $T=\lfloor N/U\rfloor$
and $\mathcal U_0=\{1\le u\le U:(u,q)=1\}$. This set has
size at least $Uq^{-o(1)}$ by inclusion-exclusion when $U$
exceeds a fixed small power of $q$, and by $u=1$ below
that power, which can be taken arbitrarily small.

\subsect{Two changes of variables}
For $u\in\mathcal U_0$, $1\le z\le T$, replace $y$ by
$y+uz$ and average over both parameters. The new base
variable $y$ ranges over $J'$ obtained by extending $J$
by $N$ integers to the left. With every summand containing
a zero coefficient taken to be zero, Cauchy in $u,x,y$ gives
\[
 |\mathcal S_a|^2
  \ll \frac{N}{|\mathcal U_0|T^2}
       \sum_{u\in\mathcal U_0}\sum_{x\in I}\sum_{y\in J'}
       \abs{\sum_{z=1}^T\beta_{y+uz}K_q\left(\frac{ax}{y+uz}\right)}^2.
\]
The diagonal in $z,z'$ costs $O(q^{o(1)}MN/T)$ by Weil
and the normalization of $\beta$. Otherwise recentre $y$
on the first denominator. The weights are now
$\beta_y\overline{\beta_{y+ub}}$, where $b=z'-z\ne0$.
There are no other cuts on $y\in J$ since $uz\le N$.
In the remaining sum over $x\in I$, replace $x$ by $x+uv$
and average over $1\le v\le V$. The base interval $I'$ is
$I$ extended by $M$ integers to the left. The only restriction
on $v$ is $x+uv\in I$, an interval. Both ratios now have
numerator $x/u+v$ and denominators $y/u,y/u+b$ before
multiplication by $a$. The use of the same $u$ makes the
second denominator independent of $u$ once $y/u$ is given.

Define
\[
 F_b(r,s)=\max_{L'\subset[1,V]}
     \abs{\sum_{v\in L'} K_q\left(\frac{a(r+v)}s\right)
                    K_q\left(\frac{a(r+v)}{s+b}\right)}
\]
over intervals $L'$, setting $F_b=0$ if $(s(s+b),q)>1$.
By Proposition~\ref{prop:moment} with $(d_0,j,\tau)=(2,l,0)$,
\begin{equation}\label{eq:pairmoment}
        \sum_{r,s\bmod q}F_b(r,s)^{2l}
                           \ll_l q^{1+o(1)}(b,q)V^{2l}.
\end{equation}
Indeed local factors of $K_q$ have multiplier
$a/(q/p)^2$ modulo $p$ and the shift $b$ is unchanged.
Write
\[
 \nu_b(r,s)=\sum_{\substack{u\in\mathcal U_0,\ x\in I',\ y\in J\\
                           x/u=r,\ y/u=s\bmod q}}
                           |\beta_y\beta_{y+ub}|.
\]
For an expression $F$ depending on $b$ put
$\langle F\rangle=T^{-2}\sum_{1\le z\ne z'\le T}F(z'-z)$.
What we have obtained is
\begin{equation}\label{eq:postshift}
 \frac{|\mathcal S_a|^2}{MN}\ll q^{o(1)}
   \left(\frac1T+\frac1{UMV}
      \left\langle\sum_{r,s}\nu_b(r,s)F_b(r,s)\right\rangle\right).
\end{equation}

\subsect{Counting with one coefficient fixed}
By Cauchy $\sum\nu_b\le2UM$. We claim that
\begin{equation}\label{eq:weighted}
 \left\langle\sum_{r,s}\nu_b(r,s)^2\right\rangle
                     \ll q^{o(1)}\frac MT(1+MU/q).
\end{equation}
For fixed $u,y$ bound the sum over $x\in I'$ of the
sizes of the fibres of $(x/u,y/u)$. For any $u'$, the
second coordinate fixes $y'$ modulo $q$, hence in $J$.
Put $d=(u,u')$, $D=\max(u,u')$. For the first coordinate
we require
\[
               x(u'/d)-x'(u/d)=kq.
\]
The left side ranges over an interval of length $O(MD/d)$
irrespective of the origin of $I'$. For each $k$ there are
$O(1+Md/D)=O(Md/D)$ solutions by coprimality since
$D\le U\le M$. Thus for this $u'$ we have
$O(Md/D+M^2/q)$ choices. The sum of $(u,u')/\max(u,u')$
over $u'\le U$ is $O(\tau(u)\log(2U))$ by grouping
according to the divisors of $u$. This proves the bound
$q^{o(1)}M(1+MU/q)$ for the sum of fibre sizes.

Apply Cauchy on each fibre and insert this last bound.
It remains to show
\[
   \left\langle\sum_{u\in\mathcal U_0}\sum_y
          |\beta_y|^2|\beta_{y+ub}|^2\right\rangle
                           \ll q^{o(1)}/T.
\]
Each $b$ has multiplicity at most $T$. For $0<|m|\le N$
there are at most $\tau(|m|)$ ways to have $ub=m$.
Summing the two coefficient squares over $y,y+m$ now
costs at most one. This proves \eqref{eq:weighted}.

Finally $\langle(b,q)\rangle\le2\tau(q)$ by summing
divisors over nonzero differences. H\"older jointly over
$r,s,z,z'$ with \eqref{eq:pairmoment} and \eqref{eq:weighted}
bounds the off-diagonal term of \eqref{eq:postshift} by
\[
 \frac{q^{o(1)}}{UMV}(UM)^{1-1/l}
       \left(\frac MT(1+MU/q)\right)^{1/(2l)}
        (qV^{2l})^{1/(2l)}
       \ll q^{o(1)}\left(\frac q{UMN}+\frac1N\right)^{1/(2l)}
\]
since $UT\asymp N$. Take the square root.
At the square root scale use $l=4$ and $U=\lfloor M/V\rfloor$.
\end{proof}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in
developing the arguments, writing this manuscript, checking
the references and conducting internal reviews. Numerical
checks on small finite fields and composite moduli concerned
trace identities and normalizations. Other checks used
the Weyl dimension formula and exact rational arithmetic
for the inequalities between exponents. They do not establish
the monodromy or asymptotic bounds. The arguments are proposed
proofs. No part is claimed to have been verified and understood
by a human. The results have not been formally verified in Lean.

\end{document}